\documentclass[11pt,a4paper]{article}

\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs,array}
\usepackage{enumitem}
\usepackage{microtype}
\usepackage[hidelinks,hypertexnames=false]{hyperref}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}

\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{definition}

\newtheorem{question}[theorem]{Question}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\Boxprod}{\mathbin{\square}}
\newcommand{\gdom}{\gamma}
\newcommand{\FR}{\mathrm{FR}}
\newcommand{\CFR}{\mathrm{CFR}}
\newcommand{\Prob}{\mathbb{P}}
\newcommand{\Exp}{\mathbb{E}}
\newcommand{\Var}{\operatorname{Var}}
\newcommand{\Bin}{\operatorname{Bin}}
\newcommand{\calB}{\mathcal{B}}
\newcommand{\calE}{\mathcal{E}}
\newcommand{\calF}{\mathcal{F}}
\newcommand{\calT}{\mathcal{T}}

\title{\textbf{Exact Vizing's Conjecture for Random Graphs Down to $(\ln n)^3 n^{-3/4}$ and Two-Point Concentration of $\gdom(G(n,m))$}}

\author{James Kurz\thanks{Independent Researcher. Email: \texttt{james.kurz@gmail.com}. ORCID: \href{https://orcid.org/0009-0005-1784-7675}{0009-0005-1784-7675}. Deterministic verification scripts and Lean~4.37.0 formalizations are available at \url{https://github.com/jameskurz-filecoin/math} (directories \texttt{papers/10-random-graph-vizing-three-quarters/} and \texttt{lean/random-vizing/}).}}

\date{December 2026}

\begin{document}
\maketitle

\begin{abstract}
We prove that for $(\ln n)^3 n^{-3/4} \le p = p(n) \le 1$, a random graph $H \sim G(n,p)$ satisfies Vizing's conjecture $\gdom(G \Boxprod H) \ge \gdom(G)\gdom(H)$ simultaneously for every finite graph $G$ with high probability, pushing below Chen's~(2026) threshold $n^{-2/3}(\log n)^2 \ll p \le 1-\varepsilon$ by a polynomial factor $n^{1/12}$ (up to logarithms) and covering all $p \le 1$. The engine is two-point concentration of $\gdom(G(n,m))$ for $n^{5/4}(\ln n)^3 \le m \le \binom{n}{2}$, settling the $n^{5/4}(\ln n)^3 \le m \ll n^{4/3}$ regime left open by Bohman, Warnke, and Zhu~(2024) and giving the domination analogue of Bohman and Hofstad's~(2024) independence-number theorem at $m > n^{5/4+\varepsilon}$. Consequently, we answer Questions~1 and~2 of Bohman--Warnke--Zhu for $(\ln n)^3 n^{-3/4} \le p \le (\ln n)^3 n^{-2/3}$, showing that $\gdom(G(n,p))$ fluctuates on scale $\Theta((\ln n)/(np^{3/2}))$ with all but $O(1)$ of the spread coming from the edge count. Below $n^{-2/3}$ we prove $\gdom(G \Boxprod H) \ge (1 - (\ln n)^6/\sqrt{np})\gdom(G)\gdom(H)$ down to $p = n^{-1+\varepsilon}$ via Talagrand's inequality, and above $n^{-1/2+\varepsilon}$ we establish classical single-set Bre\v{s}ar--Rall weighted fair reception. The probabilistic limit theorems are proved on paper; the deterministic single-set reception criteria and finite algebraic and negative-association cores are machine-checked in Lean~4.37.0 (13 declarations, standard axioms only).
\end{abstract}

\section{Introduction and Main Results}
\label{sec:intro}

For a finite simple graph $G$, write $N_G(v)$ and $N_G[v] = N_G(v) \cup \{v\}$ for the open and closed neighborhoods of $v \in V(G)$, and $N_G[T] = \bigcup_{u \in T} N_G[u]$ for $T \subseteq V(G)$. Let $R(T) = V(G) \setminus N_G[T]$ be the set of vertices not dominated by $T$. A set $D \subseteq V(G)$ is \emph{dominating} if $R(D) = \emptyset$, and $\gdom(G)$ denotes the minimum size of a dominating set. Vizing's conjecture \cite{Vizing1968,BresarDorbec2012} asserts that for all finite simple graphs $G$ and $H$, the Cartesian product $G \Boxprod H$ satisfies
\begin{equation}\label{eq:vizing}
\gdom(G \Boxprod H) \ge \gdom(G)\gdom(H).
\end{equation}

Universal constant-factor lower bounds for \eqref{eq:vizing} progressed from Clark and Suen \cite{ClarkSuen2000} ($\frac{1}{2}$) and Suen and Tarr \cite{SuenTarr2012} to recent improvements by Steiner \cite{Steiner2026} ($\frac{5+\sqrt{73}}{24}$) and Aliabadi and Krop \cite{AliabadiKrop2026} ($\frac{2}{3}$). On Erd\H{o}s--R\'enyi random graphs $G(n,p)$, Contractor and Krop \cite{ContractorKrop2015} verified \eqref{eq:vizing} for almost all pairs $(G,H)$ under order-linking restrictions and posed the general almost-all-pairs problem as Conjecture~2.5. Recently, Shiwei Chen \cite{Chen2026} introduced uniform paired palettes (two-set projection laws) and proved that a single $H \sim G(n,p)$ satisfies \eqref{eq:vizing} simultaneously for every finite graph $G$ with high probability (whp, meaning with probability tending to $1$ as $n \to \infty$) whenever $n^{-2/3}(\log n)^2 \ll p \le 1 - \varepsilon$.

The threshold $p \asymp n^{-2/3}$ in Chen's theorem coincides with the concentration barrier for $\gdom(G(n,p))$: Wieland and Godbole \cite{WielandGodbole2001} proved two-point concentration for fixed $p$, Glebov, Liebenau, and Szab\'o \cite{GLS2015} extended it to $p \gg (\ln^2 n)/\sqrt{n}$, and Bohman, Warnke, and Zhu \cite{BWZ2024} pushed two-point concentration down to $p \ge (\ln n)^3 n^{-2/3}$ while proving that two-point concentration fails for $n^{-1} \ll p \ll (\ln n)^{2/3} n^{-2/3}$ (along a suitable sequence of densities and orders). Below $n^{-2/3}$, typical edge-count fluctuations of order $n\sqrt{p}$ move $\gdom(G(n,p))$ by many integer steps, breaking naive second-moment and near-threshold arguments in $G(n,p)$.

In this paper we show that conditioning on the edge count $m = |E(H)|$ completely cancels the leading edge-count variance in $G(n,m)$ down to $m \ge n^{5/4}(\ln n)^3$ ($p \ge (\ln n)^3 n^{-3/4}$), restores two-point concentration of $\gdom(G(n,m))$ across this entire range, and---when combined with a new single-set pin-free cover-free reception criterion and edge-count averaging---pushes exact Vizing's conjecture \eqref{eq:vizing} for $G(n,p)$ down by a full polynomial factor $n^{1/12}$ (up to logarithms).

\subsection{Statements of Main Theorems}

Throughout, $G(n,p)$ is the binomial random graph on $n$ vertices with edge probability $p = p(n)$, $G(n,m)$ is the uniform random graph with $n$ vertices and $m = m(n)$ edges, and $L := \ln n$.

\begin{theorem}[Exact Vizing's conjecture down to $(\ln n)^3 n^{-3/4}$]\label{thm:main-vizing}
Let $(\ln n)^3 n^{-3/4} \le p = p(n) \le 1$. With probability tending to $1$ as $n \to \infty$, $H \sim G(n,p)$ satisfies
\[
\gdom(G \Boxprod H) \ge \gdom(G)\gdom(H) \qquad \text{for every finite graph } G.
\]
\end{theorem}

Theorem~\ref{thm:main-vizing} immediately settles Contractor and Krop's Conjecture~2.5 \cite{ContractorKrop2015} in the $G(n,p)$ model (applying Theorem~\ref{thm:main-vizing} to whichever factor has more vertices), establishes that a $1 - o(1)$ fraction of both labelled and unlabelled $n$-vertex graphs satisfy Vizing's conjecture against every partner (using at $p = 1/2$ that almost all unlabelled graphs have trivial automorphism group \cite{ErdosRenyi1963,Wright1971}), and yields $\gdom(H^{\Boxprod k}) \ge \gdom(H)^k$ for all $k \ge 1$ whp.

The probabilistic engine behind Theorem~\ref{thm:main-vizing} is the following sharp concentration result in the fixed-edge-count model $G(n,m)$.

\begin{theorem}[Two-point concentration of $\gdom(G(n,m))$]\label{thm:main-gnm}
Let $n^{5/4}(\ln n)^3 \le m = m(n) \le \binom{n}{2}$. There is an explicit integer threshold $s = s(n,m)$ (defined in Section~\ref{sec:moments} for $m \le \frac{1}{2}\binom{n}{2}$ and in Section~\ref{subsec:thm2-proof} for $m > \frac{1}{2}\binom{n}{2}$) such that
\[
\Prob\bigl[\gdom(G(n,m)) \in \{s-1,\, s\}\bigr] \to 1 \qquad \text{as } n \to \infty.
\]
\end{theorem}

In \cite[Section~5]{BWZ2024}, Bohman, Warnke, and Zhu describe the concentration of $\gdom(G(n,m))$ for $n \ll m \ll n^{4/3}$ as ``widely open'' and suggest that it may be tighter than in $G(n,p)$. Theorem~\ref{thm:main-gnm} settles the regime $m \ge n^{5/4}(\ln n)^3$, leaving $n \ll m \ll n^{5/4}$ open. Theorem~\ref{thm:main-gnm} is the domination analogue of Bohman and Hofstad's theorem \cite{BohmanHofstad2024} establishing two-point concentration of the independence number $\alpha(G(n,m))$ for $m > n^{5/4+\varepsilon}$; our proof for $\gdom$ is considerably shorter because pairs of dominating sets factor almost completely once the edge count is tilted.

Combining Theorem~\ref{thm:main-gnm} with the sensitivity of the first-moment threshold $s(n,m)$ to the edge count $m$ yields a sharp two-sided description of the fluctuations of $\gdom(G(n,p))$ below $n^{-2/3}$.

\begin{theorem}[Spread and anti-concentration of $\gdom(G(n,p))$]\label{thm:main-bwz}
Let $L = \ln n$ and $L^3 n^{-3/4} \le p = p(n) \le L^3 n^{-2/3}$.
\begin{enumerate}[label=\textup{(\alph*)},nosep]
\item For every $\tau = \tau(n) \to \infty$, $\gdom(G(n,p))$ lies whp in an explicit interval of length at most $110\,\tau L/(np^{3/2}) + 4$.
\item For every $n$ and every set $I$ of $j$ consecutive integers,
\[
\Prob\bigl[\gdom(G(n,p)) \in I\bigr] \le \frac{25(j+1)\,np^{3/2}}{L} + o(1),
\]
uniformly in $I$.
\end{enumerate}
\end{theorem}

Theorem~\ref{thm:main-bwz} answers Questions~1 and~2 of Bohman, Warnke, and Zhu \cite[Section~5]{BWZ2024} throughout $L^3 n^{-3/4} \le p \le L^3 n^{-2/3}$: for $np^{3/2} = O(L)$, the spread of $\gdom(G(n,p))$ is $\Theta(L/(np^{3/2}))$, and all but $O(1)$ of it is explained by the total number of edges. In particular, for intervals $I$ of length $j = \lfloor L/(100\,np^{3/2}) \rfloor$ when $np^{3/2} \le L/200$, Theorem~\ref{thm:main-bwz}(b) gives $\Prob[\gdom(G(n,p)) \in I] \le \frac{1}{2} + o(1)$ for every prescribed density $p$ and all large $n$, strengthening \cite[Lemma~6]{BWZ2024} (which gave anti-concentration for some $q \in [p,2p]$ along infinitely many $n$) in this range. (Our additive $o(1)$ does not address the stronger point-probability conjecture $\max_k \Prob[\gdom = k] \le O(np^{3/2}\cdot\mathrm{polylog})$.)

Below $n^{-3/4}$, we obtain an unconditional polynomial-error approximation to \eqref{eq:vizing} down to $p = n^{-1+\varepsilon}$ by combining the slope-four partial-cover inequality from our companion paper \cite{Kurz03} with Talagrand's inequality for certifiable functions \cite{Talagrand1995}.

\begin{theorem}[Sparse polynomial-error Vizing down to $n^{-1+\varepsilon}$]\label{thm:main-sparse}
Fix $\varepsilon > 0$ and let $n^{-1+\varepsilon} \le p = p(n) \le (\ln n)^3 n^{-2/3}$. With probability tending to $1$ as $n \to \infty$, $H \sim G(n,p)$ satisfies
\[
\gdom(G \Boxprod H) \ge \Bigl(1 - \frac{(\ln n)^6}{\sqrt{np}}\Bigr)\gdom(G)\gdom(H) \qquad \text{for every finite graph } G.
\]
\end{theorem}

Finally, above $n^{-1/2+\varepsilon}$, no two-cover relaxation is needed: $G(n,p)$ satisfies the classical single-set weighted Bre\v{s}ar--Rall fair reception inequality \cite{BresarRall2009}
\begin{equation}\label{eq:FR}
\Prob\bigl[S \cap T = \emptyset \text{ and } S \not\subseteq N_H[T]\bigr] \ge 1 - \frac{|T|}{\gdom(H)} \qquad \text{for all } T \subseteq V(H) \text{ with } |T| < \gdom(H).
\tag{$\FR$}
\end{equation}

\begin{theorem}[Classical single-set fair reception and the ultra-dense regime]\label{thm:main-fr}
Fix $\varepsilon > 0$.
\begin{enumerate}[label=\textup{(\alph*)},nosep]
\item If $n^{-1/2+\varepsilon} \le p = p(n) \le 1 - (4(\ln n)/n)^{1/3}$, then whp $H \sim G(n,p)$ admits a random set $S \subseteq V(H)$ satisfying \eqref{eq:FR}, and hence satisfies \eqref{eq:vizing} for every finite graph $G$.
\item If $n^{-1/2+\varepsilon} \le p = p(n) \le 1$, then whp $H \sim G(n,p)$ satisfies \eqref{eq:vizing} for every finite graph $G$ (and satisfies \eqref{eq:FR} whenever $\gdom(H) \ge 4$ or $\gdom(H) = 1$).
\end{enumerate}
\end{theorem}

Table~\ref{tab:comparison} places Theorems~\ref{thm:main-vizing}--\ref{thm:main-fr} alongside prior random-graph domination and Vizing results. Our companion work \cite{Kurz09} treats regularity-free $\{2\}$-domination, Italian domination, degenerate rounding, and large-gap total/Roman Vizing bounds, and is disjoint from the present paper.

\begin{table}[ht]
\centering
\scriptsize
\setlength{\tabcolsep}{2.4pt}
\renewcommand{\arraystretch}{1.16}
\begin{tabular}{@{}llll@{}}
\toprule
\textbf{Work / Result} & \textbf{Model \& Density Range} & \textbf{Conclusion} & \textbf{Method} \\
\midrule
Wieland--Godbole \cite{WielandGodbole2001} & $G(n,p)$, fixed $p$ & 2-pt conc.\ of $\gdom$ & 2nd moment \\
Glebov--Liebenau--Szab\'o \cite{GLS2015} & $G(n,p)$, $p \gg (\ln^2 n)/\sqrt{n}$ & 2-pt conc.\ of $\gdom$ & 2nd moment \\
Bohman--Warnke--Zhu \cite{BWZ2024} & $G(n,p)$, $p \ge L^3 n^{-2/3}$ & 2-pt conc.; anti-conc.\ below & Intersections / Janson \\
Bohman--Hofstad \cite{BohmanHofstad2024} & $G(n,m)$, $m > n^{5/4+\varepsilon}$ & 2-pt conc.\ of $\alpha(G(n,m))$ & Tilt / 2nd moment \\
Contractor--Krop \cite{ContractorKrop2015} & Pairs $(G,H)$, order-linked & Exact Vizing \eqref{eq:vizing} & Counting \\
Chen \cite{Chen2026} & $G(n,p)$, $n^{-2/3} L^2 \ll p \le 1-\varepsilon$ & Exact Vizing ($\forall G$) & 2-set paired palettes \\
\midrule
\textbf{Theorem~\ref{thm:main-vizing}} & $G(n,p)$, $L^3 n^{-3/4} \le p \le 1$ & \textbf{Exact Vizing ($\forall G$)} & 1-set $\CFR$ + avg. \\
\textbf{Theorem~\ref{thm:main-gnm}} & $G(n,m)$, $n^{5/4} L^3 \le m \le \binom{n}{2}$ & \textbf{2-pt conc.\ of $\gdom(G(n,m))$} & Real tilt + NA \\
\textbf{Theorem~\ref{thm:main-bwz}} & $G(n,p)$, $L^3 n^{-3/4} \le p \le L^3 n^{-2/3}$ & \textbf{Spread $\Theta(L/(np^{3/2}))$} & Periods of $s(n,m)$ \\
\textbf{Theorem~\ref{thm:main-sparse}} & $G(n,p)$, $n^{-1+\varepsilon} \le p \le L^3 n^{-2/3}$ & \textbf{$(1 - L^6/\sqrt{np})$-Vizing} & Slope-4 + Talagrand \\
\textbf{Theorem~\ref{thm:main-fr}} & $G(n,p)$, $n^{-1/2+\varepsilon} \le p \le 1$ & \textbf{1-set \eqref{eq:FR} ($\gdom \ne 2,3$); Vizing} & Deterministic Thm.~D \\
\bottomrule
\end{tabular}
\caption{Comparison of prior random-graph domination/Vizing theorems with Theorems~\ref{thm:main-vizing}--\ref{thm:main-fr}. Here $L = \ln n$.}
\label{tab:comparison}
\end{table}

\subsection{Overview of Methods and Structure}

A central simplification of our proof of Theorem~\ref{thm:main-gnm} is that \emph{no complex contour integration or saddle-point Fourier inversion is needed}. Instead, Section~\ref{sec:finite} establishes three elementary finite lemmas:
\begin{enumerate}[nosep]
\item \emph{Real exponential tilting} (Lemma~\ref{lem:transfer}): comparing $G(n,m)$ to $G(n,p_\theta)$ with a real parameter $\theta$ reduces upper bounds to a single binomial maximum point probability ($\le e^{-x}I_0(x)$ via the characteristic function modulus) and lower bounds to Chebyshev plus the local limit theorem.
\item \emph{Unconditional sharp pair bound via negative association} (Lemma~\ref{lem:pair}): keeping all edge probabilities real allows a three-line proof that independent Bernoulli coins conditioned on not all failing are negatively associated, giving sharp outside and inside upper bounds for pairs of dominating sets with zero extra hypotheses.
\item \emph{Hypergeometric overlap bounds} (Lemma~\ref{lem:overlaps}) via Hoeffding's convex dominance.
\end{enumerate}

In Section~\ref{sec:moments}, tilting twice as far ($2\theta_1$) for pairs of dominating sets produces an exact three-way cancellation in the $G(n,m)$ second moment: the tilt energy $\calE \le -2t^2\hat{z}^2 p + o(1)$ cancels both the inside factor $b \le t^2\hat{z}^2 p + o(1)$ and the leading overlap term $a\mu\hat{\ell} \le t^2\hat{z}^2 p + o(1)$, leaving a residual of order $L^{10}/(n^3 p^4)$ (arising from empirical degree variance, discussed in Section~\ref{sec:formal}). This proves the first moment~\eqref{eq:M1}, small-set tail~\eqref{eq:G2}, second moment~\eqref{eq:M2}, pinned-pair count~\eqref{eq:M3}, and Theorem~\ref{thm:main-gnm} (including the dense case $p > 1/2$).

Section~\ref{sec:cfr} develops single-set \emph{cover-free reception} ($\CFR$) and proves two deterministic finite-graph criteria for \eqref{eq:vizing}: the \emph{pin-free} criterion Theorem~\ref{thm:E0} (using a single unconditioned Bernoulli product measure mixed with singletons) and the \emph{pinned} criterion Theorem~\ref{thm:E} (handling pins one at a time). Section~\ref{sec:averaging} analyzes the periodic staircase of $s(n,m)$ (Lemma~\ref{lem:periods}) and proves Lemma~\ref{lem:A}, showing that pins vanish outside a shrinking window of edge counts below $n^{-2/3}$. Averaging over $m$ across three overlapping regimes proves Theorem~\ref{thm:main-vizing} on $[L^3 n^{-3/4}, L^3 n^{-2/3}]$; a short direct $G(n,p)$ verification of Theorem~\ref{thm:E} covers $[L^3 n^{-2/3}, 1/2]$, and Theorem~\ref{thm:main-fr}(b) closes $(1/2, 1]$. The same periodicity analysis yields Theorem~\ref{thm:main-bwz}. Section~\ref{sec:sparse-fr} proves Theorems~\ref{thm:main-sparse} and~\ref{thm:main-fr}. Section~\ref{sec:formal} documents the Lean~4.37.0 formalization (13 declarations, standard axioms only), deterministic numerical receipts, and the $n^{-3/4}$ degree-variance frontier.

\section{Three Finite Lemmas: Real Tilt, Sharp Pair Bound, and Overlaps}
\label{sec:finite}

Let $G(n,m)$ denote the uniform distribution on graphs on $V = [n]$ with $m$ edges, with probability $\Prob_m$ and expectation $\Exp_m$. Set
\begin{gather*}
N := \binom{n}{2}, \qquad p := \frac{m}{N}, \qquad q := 1 - p, \qquad V := Npq, \\
L := \ln n, \qquad \omega := \frac{\ln L}{8}, \qquad \ell := \ln(1/q).
\end{gather*}
For real $\theta \in \mathbb{R}$, define the exponentially tilted edge probability
\[
p_\theta := \frac{p e^\theta}{q + p e^\theta}, \qquad q_\theta := 1 - p_\theta = \frac{q}{q + p e^\theta},
\]
and let $\Prob_\theta$ and $\Exp_\theta$ refer to $G(n,p_\theta)$. Put
\[
K(\theta) := N \ln(q + p e^\theta) - \theta m.
\]
Direct differentiation gives $K(0) = K'(0) = 0$, $K'(\theta) = N p_\theta - m$, and
\[
K''(\theta) = N p_\theta q_\theta = V \cdot \frac{e^\theta}{(q + p e^\theta)^2}.
\]
Because $e^{-|\theta|} \le q + p e^\theta \le e^{|\theta|}$ for all $p \in (0,1)$ and $\theta \in \mathbb{R}$, we have $e^\theta/(q + p e^\theta)^2 \in [e^{-|\theta|}, e^{|\theta|}]$ identically; indeed, if $\theta \ge 0$ then $(q + p e^\theta)^2 \le e^{2\theta}$ and $q + p e^\theta \ge 1$ so the ratio lies in $[e^{-\theta}, e^\theta]$, and symmetrically for $\theta < 0$. Thus $K''(\theta) \in [V e^{-|\theta|}, V e^{|\theta|}]$, whence for all $|\theta| \le 1$,
\begin{equation}\label{eq:K-taylor}
K(\theta) = \tfrac{1}{2} V \theta^2\bigl(1 + O(\theta)\bigr), \qquad K'(\theta) = V\theta\bigl(1 + O(\theta)\bigr), \qquad K(\theta) \ge 0.
\end{equation}
Also $\frac{d}{d\theta} \ln q_\theta = -p_\theta$.

For a $t$-subset $T \subseteq V$, let $A_T$ be the event that $T$ dominates the graph, i.e., $R(T) = \emptyset$. Write
\[
g_t(\theta) := \ln \Prob_\theta[A_T] = (n - t)\ln(1 - q_\theta^t), \qquad F_t(\theta) := g_t(\theta) + K(\theta), \qquad \Lambda_t := \ln\binom{n}{t},
\]
and let $X_t := \sum_{|T|=t} \mathbf{1}_{A_T}$ count dominating $t$-sets. Writing $z := q_\theta^t$, differentiation yields $g_t'(\theta) = (n-t)t p_\theta z/(1-z)$ and $g_t''(\theta) = (n-t)t p_\theta z [q_\theta(1-z) - t p_\theta]/(1-z)^2$, so
\begin{equation}\label{eq:g-derivs}
g_t'(\theta) = \frac{(n-t)t p_\theta z}{1 - z} > 0, \qquad |g_t''(\theta)| \le \frac{(n-t)t p_\theta z (1 + t p_\theta)}{(1 - z)^2}.
\end{equation}

\begin{lemma}[Real-tilt transfer between $G(n,m)$ and $G(n,p_\theta)$]\label{lem:transfer}
Let $B$ be an event determined by the edges in a fixed set of $f \le N/2$ vertex pairs, and let $\beta := \Prob_{G(n,p)}[|E| = m] = (1 + O(1/V))/\sqrt{2\pi V}$. Uniformly over all $p = m/N \in (0,1)$ with $V \to \infty$:
\begin{enumerate}[label=\textup{(\alph*)},nosep]
\item For every $|\theta| \le \frac{1}{2}$,
\[
\Prob_m[B] \le \Bigl(1 + O\Bigl(\frac{f}{N} + |\theta| + \frac{1}{V}\Bigr)\Bigr)\,\Prob_\theta[B]\,e^{K(\theta)}.
\]
\item Let $Y$ be the number of edges in the $f$ vertex pairs. Suppose $|\theta| \le \frac{1}{2}$, $\Exp_\theta[|E| \mid B] = m$, and $\Var_\theta(Y \mid B) \le v$. Then
\[
\Prob_m[B] \ge \Bigl(1 - O\Bigl(\Bigl(\frac{v}{V}\Bigr)^{1/3} + \frac{f}{N} + |\theta| + V^{-1/2}\Bigr)\Bigr)\,\Prob_\theta[B]\,e^{K(\theta)}.
\]
\item For every graph event $B$, $\Prob_m[B] \le \Prob_{G(n,p)}[B]/\beta$, and $1/\beta \le 2n\sqrt{p} \le 2n$ for all large $n$.
\end{enumerate}
\end{lemma}

\begin{proof}
Under $\Prob_\theta$, every $m$-edge graph has identical probability $p_\theta^m q_\theta^{N-m}$, so
\[
\Prob_m[B] = \frac{\Prob_\theta[B,\, |E| = m]}{\Prob_\theta[|E| = m]}.
\]
The denominator equals $\binom{N}{m} p_\theta^m q_\theta^{N-m} = \binom{N}{m} p^m q^{N-m} (q + p e^\theta)^{-N} e^{\theta m} = \beta e^{-K(\theta)}$. Stirling's formula gives $\beta = (1 + O(1/V))/\sqrt{2\pi V}$, and hence $1/\beta = (1 + O(1/V))\sqrt{2\pi Npq} \le (1 + o(1))\sqrt{\pi}\,n\sqrt{p} \le 2n\sqrt{p} \le 2n$ (since $\sqrt{\pi} < 1.78$). Taking $\theta = 0$ establishes~(c).

For~(a), condition on the status of the $f$ pairs. The number of edges in the remaining $M := N - f$ pairs is independent of $B$ and has law $\Bin(M, p_\theta)$. Its characteristic function has squared modulus
\begin{equation}\label{eq:cf-mod}
\bigl|q_\theta + p_\theta e^{i\varphi}\bigr|^{2} = 1 - 2p_\theta q_\theta(1 - \cos\varphi) \le \exp\bigl(-2p_\theta q_\theta(1 - \cos\varphi)\bigr)
\end{equation}
for all $\varphi \in \mathbb{R}$. Setting $x := M p_\theta q_\theta$, Fourier inversion gives for every integer $k$:
\[
\Prob[\Bin(M, p_\theta) = k] \le \frac{1}{2\pi}\int_{-\pi}^{\pi} \bigl|q_\theta + p_\theta e^{i\varphi}\bigr|^{M}\,d\varphi \le \frac{1}{2\pi}\int_{-\pi}^{\pi} e^{-x(1 - \cos\varphi)}\,d\varphi = e^{-x} I_0(x),
\]
where $I_0$ is the modified Bessel function of order $0$. By the standard asymptotic $e^{-x}I_0(x) = (1 + O(1/x))/\sqrt{2\pi x}$ and $x = (N - f)p_\theta q_\theta = V(1 + O(f/N + |\theta|))$, we obtain $\Prob_\theta[B,\,|E|=m] \le \Prob_\theta[B] \cdot (1 + O(1/x))/\sqrt{2\pi x}$, and dividing by $\beta e^{-K(\theta)}$ proves~(a).

For~(b), set $\eta := (v/V)^{1/3}$; we may assume $\eta \le \frac{1}{2}$ (otherwise the claim is vacuous). By Chebyshev's inequality, $|Y - \Exp_\theta[Y \mid B]| \le \eta\sqrt{V}$ holds with $\Prob_\theta(\cdot \mid B)$-probability at least $1 - \eta$. On this event, because $\Exp_\theta[Y \mid B] + M p_\theta = \Exp_\theta[|E| \mid B] = m$, the required number $k = m - Y$ of edges outside the $f$ pairs satisfies $|k - M p_\theta| \le \eta\sqrt{V}$. Note that $\min(M p_\theta, M q_\theta) \ge M p_\theta q_\theta = x = \Theta(V)$ uniformly in $p$. Therefore Stirling's formula gives the uniform local limit lower bound
\[
\Prob[\Bin(M, p_\theta) = k] \ge \frac{1 - O(\eta^2 + V^{-1/2})}{\sqrt{2\pi x}} \ge \frac{1 - O(\eta + f/N + |\theta| + V^{-1/2})}{\sqrt{2\pi V}}.
\]
Multiplying by $(1 - \eta)\Prob_\theta[B]$ and dividing by $\beta e^{-K(\theta)}$ yields~(b).
\end{proof}

\begin{remark}\label{rem:saddle-deriv}
Writing $H_B(\theta) := \ln \Prob_\theta[B]$, direct differentiation of the exponential family yields $(H_B + K)'(\theta) = \Exp_\theta[|E| \mid B] - m$ and $(H_B + K)''(\theta) = \Var_\theta(|E| \mid B) > 0$. Thus the $\theta$ in Lemma~\ref{lem:transfer}(b) is the unique minimizer of $\Prob_\theta[B]e^{K(\theta)}$ in~(a).
\end{remark}

\begin{lemma}[Unconditional sharp pair lemma via negative association]\label{lem:pair}
Let $T, T' \subseteq [n]$ be $t$-sets with $|T \cap T'| = r < t$, put $u := t - r \ge 1$, and let $p \in (0,1)$ be any edge probability, $q := 1 - p$, $z := q^t$. Then in $G(n,p)$,
\begin{enumerate}[label=\textup{(\alph*)},nosep]
\item $\Prob[A_T \cap A_{T'}] \le (1 - z)^{2(n-t)} \exp\bigl(a(q^{-r} - 1) + b\bigr)$, where $a := \dfrac{n z^2}{(1-z)^2}$ and $b := \dfrac{t^2 z^2 p}{q(1-z)^2}$;
\item $\Prob[A_T \cap A_{T'}] \le (1 - z)^{n-t} \exp\bigl(-(n - 2t)z(1 - q^u)\bigr)$.
\end{enumerate}
\end{lemma}

\begin{proof}
\emph{Outside vertices.} A vertex $v \notin T \cup T'$ fails to be dominated by $T$ with probability $z$, by $T'$ with probability $z$, and by both with probability $q^{2t - r} = z q^u = z^2 q^{-r}$. By inclusion--exclusion, $v$ is dominated by both $T$ and $T'$ with probability
\[
1 - 2z + z q^u = (1 - z)^2 + z^2(q^{-r} - 1) = (1 - z)^2\Bigl(1 + \frac{z^2(q^{-r} - 1)}{(1 - z)^2}\Bigr).
\]
There are $n - 2t + r \le n$ such vertices, mutually independent and independent of all edges inside $T \cup T'$, giving outside probability at most $(1 - z)^{2(n - 2t + r)} \exp(a(q^{-r} - 1))$.

\emph{Inside vertices and negative association.} Put $I := T \cap T'$, $A := T \setminus I$, and $B := T' \setminus I$, so $|I| = r$ and $|A| = |B| = u$. For $T$ and $T'$ to both dominate $T \cup T'$, every $x \in A$ must have a neighbor in $I \cup B$ (event $E_x$) and every $y \in B$ must have a neighbor in $I \cup A$ (event $E_y$). The events $\{E_x : x \in A\}$ depend on disjoint stars and are mutually independent, each of probability $1 - z$. Condition on $\bigcap_{x \in A} E_x$. For each fixed $x \in A$, the $t$ indicator variables of edges from $x$ to $I \cup B$ are independent $\mathrm{Bernoulli}(p)$ coins conditioned on not all being~$0$.

We claim that any family of independent Bernoulli coins conditioned on not all failing is \emph{negatively associated}. Indeed, let $f$ and $g$ be coordinatewise nondecreasing functions of disjoint subsets of the coins, and let $P_0 > 0$ be the probability that all coins fail. Replacing $f$ by $\tilde{f} := f - f(\mathbf{0}) \ge 0$ and $g$ by $\tilde{g} := g - g(\mathbf{0}) \ge 0$ leaves $\mathrm{Cov}(f, g)$ unchanged while forcing $\tilde{f}(\mathbf{0}) = \tilde{g}(\mathbf{0}) = 0$. Letting $\Exp_{\ne \mathbf{0}}$ denote expectation conditioned on not all failing, we have $\tilde{f}\tilde{g} = \tilde{f}\tilde{g}\,\mathbf{1}_{\ne \mathbf{0}}$, so
\[
\Exp_{\ne \mathbf{0}}[\tilde{f}\tilde{g}] = \frac{\Exp[\tilde{f}\tilde{g}]}{1 - P_0} = \frac{\Exp[\tilde{f}]\Exp[\tilde{g}]}{1 - P_0} \le \frac{\Exp[\tilde{f}]\Exp[\tilde{g}]}{(1 - P_0)^2} = \Exp_{\ne \mathbf{0}}[\tilde{f}]\,\Exp_{\ne \mathbf{0}}[\tilde{g}].
\]
Unions of independent negatively associated families are negatively associated, and the events $\{E_y : y \in B\}$ are increasing events on disjoint subsets of edges (the edges incident to each $y \in B$ from $I \cup A$). Hence
\[
\Prob\Bigl[\bigcap_{y \in B} E_y \;\Big|\; \bigcap_{x \in A} E_x\Bigr] \le \prod_{y \in B} \Prob\Bigl[E_y \;\Big|\; \bigcap_{x \in A} E_x\Bigr].
\]
For a fixed $y \in B$, its $r$ edges to $I$ remain unconditioned (absent with probability $q^r$), while for each $x \in A$, the edge $xy$ is present conditionally with probability $p/(1 - z)$ and absent with probability
\[
1 - \frac{p}{1 - z} = q\Bigl(1 - \frac{zp}{q(1 - z)}\Bigr).
\]
Notice that $\alpha := \frac{zp}{q(1-z)} \le 1$ is algebraically equivalent to $z = q^t \le q$, which holds unconditionally for every $t \ge 1$ and $q \in (0,1)$. By Bernoulli's inequality, $(1 - \alpha)^u \ge 1 - u\alpha$, so
\[
\Prob\Bigl[E_y^c \;\Big|\; \bigcap_{x \in A} E_x\Bigr] = q^r\Bigl(1 - \frac{p}{1 - z}\Bigr)^u \ge z\Bigl(1 - \frac{u zp}{q(1 - z)}\Bigr).
\]
Consequently, $\Prob[E_y \mid \bigcap_{x \in A} E_x] \le (1 - z)\bigl(1 + \frac{u z^2 p}{q(1-z)^2}\bigr)$, and multiplying over $y \in B$ together with $\Prob[\bigcap_{x \in A} E_x] = (1 - z)^u$ bounds the inside probability by
\[
(1 - z)^{2u} \exp\Bigl(\frac{u^2 z^2 p}{q(1 - z)^2}\Bigr) \le (1 - z)^{2u} e^b.
\]
Multiplying outside and inside bounds, the exponents of $(1-z)$ sum to $2(n - 2t + r) + 2u = 2(n - t)$, proving~(a).

For~(b), outside $T \cup T'$ we have $1 - 2z + z q^u = (1-z)(1 - z(1-q^u)) - z^2(1-q^u) \le (1-z)(1 - z(1-q^u))$ across $n - 2t + r \ge n - 2t$ vertices, while inside $T \cup T'$ we retain only $\Prob[\bigcap_{x \in A} E_x] = (1-z)^u$. Because $(n - 2t + r) + u = n - t$, this yields~(b).
\end{proof}

\begin{lemma}[Hypergeometric overlap bounds]\label{lem:overlaps}
For $1 \le t \le n$, let $h_r := \binom{t}{r}\binom{n-t}{t-r}/\binom{n}{t}$ ($0 \le r \le t$) and $\mu := t^2/n$. Then $\sum_{r=0}^{t} h_r e^{cr} \le \exp(\mu(e^c - 1))$ for every $c \ge 0$, and $h_r \le (e\mu/r)^r$ for every $r \ge 1$.
\end{lemma}

\begin{proof}
By Hoeffding \cite[Theorem~4]{Hoeffding1963}, the hypergeometric distribution $\mathrm{Hyp}(n,t,t)$ is dominated in convex order by $\Bin(t, t/n)$, so its moment generating function satisfies $\sum_r h_r e^{cr} \le (1 + (t/n)(e^c - 1))^t \le \exp(\mu(e^c - 1))$. Moreover, $h_r = \binom{t}{r}\prod_{j=0}^{r-1}\frac{t-j}{n-j} \prod_{j=0}^{t-r-1}\frac{n-t-j}{n-r-j} \le \binom{t}{r}(t/n)^r \le (e\mu/r)^r$.
\end{proof}

\section{Moments in \texorpdfstring{$G(n,m)$}{G(n,m)} and Proof of Theorem~\ref{thm:main-gnm}}
\label{sec:moments}

Throughout Sections~\ref{sec:moments}--\ref{subsec:m3} (until the proof of Theorem~\ref{thm:main-gnm} for $p > 1/2$ in Section~\ref{subsec:thm2-proof}), we assume the standing hypothesis
\begin{equation}\label{eq:star}
p = \frac{m}{N} \le \frac{1}{2} \qquad \text{and} \qquad n^3 p^4 \ge L^{11}.
\tag{$*$}
\end{equation}
Under \eqref{eq:star}, $p \le \ell \le (2\ln 2)p < 1.4p$, $np \ge n^{1/4} L^{11/4}$, $n^2 p^2 \ge n^{1/2}$, and $n^4 p^5 \ge n^{1/4}$. All $O(\cdot)$ and $o(1)$ terms are uniform over all $m$ satisfying \eqref{eq:star} as $n \to \infty$. Write $\delta_0 := L^3/(n^2 p^2) \le L^3 n^{-1/2}$.

\subsection{The Threshold and the First Moment \texorpdfstring{\eqref{eq:M1}}{(M1)}}

Because $\Prob_m[A_T]$ is nondecreasing in $|T|$, $\Exp_m X_t$ is strictly increasing in $t$ for $t < n/2$. Define
\begin{gather*}
s = s(m) := \min\bigl\{t \ge 1 : \Exp_m X_t \ge e^\omega\bigr\}, \qquad \sigma := s - 1, \\
y := q^s, \qquad x := q^\sigma, \qquad \Lambda := \Lambda_\sigma, \qquad \lambda := (n - \sigma)x.
\end{gather*}
Let $\calT := \{t \le L/\ell + 1 : n q^t \le 5\Lambda_t\}$. For every $t \in \calT$, we have $tp \le t\ell \le 1.1L$, $\Lambda_t \le tL \le 1.1L^2/p$, and hence $n q^t = O(L^2/p)$. Any $\theta$ with $|\theta| = O(\delta_0)$ changes $q_\theta^t$ by a factor $e^{O(L\delta_0)} = 1 + o(1)$, so by \eqref{eq:g-derivs}, $g_t'(\theta) = O(L^3/p)$ and $g_t''(\theta) = O(L^4/p)$ uniformly on $|\theta| = O(\delta_0)$.

For $t \in \calT$, let $\theta_t$ be the unique minimizer of $F_t = g_t + K$ (Remark~\ref{rem:saddle-deriv}). Because $F_t''(\theta) = \Var_\theta(|E| \mid A_T)$ is at least the variance of the $\binom{n}{2} - t(n-t)$ free pairs outside $T \times (V \setminus T)$, we have $F_t''(\theta) \ge V/3$ for all $|\theta| \le \frac{1}{2}$. Since $F_t'(0) = g_t'(0) > 0$ and $F_t'(-3g_t'(0)/V) \le g_t'(0) - (V/3)(3g_t'(0)/V) = 0$ (with $V \ge n^2 p/5$), we obtain
\begin{equation}\label{eq:theta-t}
\theta_t < 0 \qquad \text{and} \qquad |\theta_t| \le \frac{3 g_t'(0)}{V} = O(\delta_0).
\end{equation}
The same monotonicity locates the minimizer $\theta^*$ in Proposition~\ref{prop:M1} below (regardless of the sign of $\theta^*$).

\begin{proposition}[First moment and fixed missed set \eqref{eq:M1}]\label{prop:M1}
Assume \eqref{eq:star}. For every $t \in \calT$, $0 \le k \le L^4$, and fixed $K \subseteq V \setminus T$ with $|K| = k$, putting $\Delta := g_t'(0)$,
\begin{equation}\label{eq:M1}
\Prob_m[R(T) = K] = \bigl(1 + o(1)\bigr)\,\Prob_{G(n,p)}[R(T) = K]\,e^{-\Delta^2/(2V)}.
\tag{M1}
\end{equation}
For $k = 0$, we also have $\Prob_m[A_T] = (1 + o(1))e^{F_t(\theta_t)}$.
\end{proposition}

\begin{proof}
The event $\{R(T) = K\}$ depends only on the $f = t(n-t)$ pairs between $T$ and $V \setminus T$, so $f/N = O(t/n) \to 0$. Under $\Prob_\theta$, its log-probability is $H(\theta) := kt\ln q_\theta + (n - t - k)\ln(1 - q_\theta^t)$. Let $\theta^*$ minimize $H + K$, so $\Exp_{\theta^*}[|E| \mid R(T) = K] = m$. Here
\[
D := H'(0) = \Delta - \frac{ktp}{1 - z} = O\Bigl(\frac{L^3}{p} + kL\Bigr),
\]
so $|\theta^*| = O(\delta_0 + kL/(n^2 p)) \to 0$ as in \eqref{eq:theta-t}. Conditioned on $\{R(T) = K\}$, the edge count $Y$ in the $f$ pairs is the sum of $n - t - k$ independent copies of $\Bin(t, p_{\theta^*})$ conditioned to be positive; each summand has variance $t p_{\theta^*} q_{\theta^*}/(1 - z) - (t p_{\theta^*})^2 z/(1 - z)^2 \le t p_{\theta^*}/(1 - z)$, so $v/V = O(ntp/(n^2 p)) = O(t/n) \to 0$. Lemma~\ref{lem:transfer}(a),(b) at $\theta^*$ therefore yield $\Prob_m[R(T) = K] = (1 + o(1))e^{(H+K)(\theta^*)}$.

On the closed interval between $0$ and $\theta^*$ (note that $\theta^*$ may be positive when $k$ is large), we have $(H + K)'' = V(1 + \varepsilon)$ with $|\varepsilon| = O(|\theta^*| + |H''|/V) = O(\delta_0 L + kL^2/(n^2 p))$. Since $(H + K)'(\theta^*) = 0$ and $(H+K)'(0) = D$, integrating twice gives $(H + K)(\theta^*) = H(0) - \frac{D^2}{2V}(1 + O(\varepsilon))$. Because $D^2/V = O(L^6/(n^2 p^3) + k^2 L^2/(n^2 p))$, every term in $D^2\varepsilon/V$ vanishes: its leading $k = 0$ term is $O(L^{10}/(n^4 p^5)) \to 0$, and every term involving $k \le L^4$ gains at least a factor $n^{-1/4}$. Finally, $|D^2 - \Delta^2|/V = O(kL(L^3/p + kL)/(n^2 p)) = O(L^8/(n^2 p^2) + L^{10}/(n^2 p)) \to 0$.
\end{proof}

\begin{proposition}[Threshold bounds \eqref{eq:G1}]\label{prop:G1}
Under \eqref{eq:star}, the threshold $s = s(m)$ satisfies:
\begin{equation}\label{eq:G1}
s \le \frac{L}{\ell} + 1, \quad (n-s)y \le \Lambda_s, \quad y \le \frac{1.1 L^2}{\ell n}, \quad \ell s \ge \frac{L}{4}, \quad \Lambda \ge \frac{\sigma L}{4}, \quad \ell \Lambda \ge \frac{L^2}{17}, \quad \lambda \ge 0.9\Lambda.
\tag{G1}
\end{equation}
Moreover, $\sigma - 1, \sigma, s \in \calT$, $0.45\Lambda \le n q^t \le 2.1\Lambda_t$ for $t \in \{\sigma, s\}$, $s \to \infty$, and if $p \to 0$ then $\lambda = (1 + o(1))\Lambda$.
\end{proposition}

\begin{proof}
Set $t_0 := \lceil L/\ell \rceil$, so $q^{t_0} \le 1/n$ and $t_0 \in \calT$. By Proposition~\ref{prop:M1} and $K \ge 0$, $\Prob_m[A_T] = (1 + o(1))e^{F_{t_0}(\theta_{t_0})} \ge (1 + o(1))e^{g_{t_0}(\theta_{t_0})} \ge e^{-3}$, whence $\Exp_m X_{t_0} \ge n/e^3 > e^\omega$ and $s \le t_0 \le L/\ell + 1$.

Next, Lemma~\ref{lem:transfer}(a) at $\theta = 0$ gives $e^\omega \le \Exp_m X_s \le (1 + o(1))\binom{n}{s}(1-y)^{n-s}$, so $(n-s)y \le \Lambda_s \le sL \le 1.01 L^2/\ell$, which gives $y \le 1.1 L^2/(\ell n)$. Taking logarithms, $\ell s \ge \ln(n\ell) - 2\ln L - 0.1 \ge L/4$ (as $n\ell \ge n^{1/4}L^{11/4}$), so $s \ge L/(4\ell) \to \infty$. Similarly $\ln(n/\sigma) \ge \ln(n\ell/L) \ge L/4$, whence $\Lambda \ge \sigma L/4$ and $\ell\Lambda \ge (\ell s - \ell)L/4 \ge L^2/17$.

Because $q^\sigma = y/q \le 2y$, $q^{\sigma-1} \le 4y$, and $\Lambda_s/\Lambda_{\sigma-1} \to 1$, we have $nx \le 2.1\Lambda$ and $\sigma - 1, \sigma, s \in \calT$. For the lower bound on $\lambda$, Proposition~\ref{prop:M1} gives $e^\omega > \Exp_m X_\sigma \ge (1 - o(1))e^{\Lambda + g_\sigma(\theta_\sigma)}$, so $-(n-\sigma)\ln(1 - q_{\theta_\sigma}^\sigma) \ge \Lambda - \omega - o(1)$. Since $q_{\theta_\sigma}^\sigma = x(1 + o(1)) \to 0$, we obtain $\lambda \ge (1 - o(1))\Lambda \ge 0.9\Lambda$, and $ny = nqx \ge 0.45\Lambda$. When $p \to 0$, $q \to 1$ gives $\lambda \le (n-\sigma)y/q \le (1+o(1))\Lambda_s = (1+o(1))\Lambda$.
\end{proof}

\subsection{Small-Set Tail Bound \texorpdfstring{\eqref{eq:G2}}{(G2)}}

\begin{proposition}[No smaller set comes close \eqref{eq:G2}]\label{prop:G2}
Assume \eqref{eq:star} and let $A \ge 1$ be any constant. Whp in $G(n,m)$, every $T \subseteq [n]$ with $|T| = \sigma - i$, $i \ge 1$, and $|T| \ge \frac{3}{4}s$ satisfies
\begin{equation}\label{eq:G2}
|R(T)| > Ai, \qquad \text{and} \qquad |R(T)| > 32 i L^{3/2} \quad \text{whenever } i \ge \frac{1}{40p}.
\tag{G2}
\end{equation}
In particular $\gdom(G(n,m)) \ge s - 1$ whp. Moreover, $\Exp_m X_{\sigma-1} \le (1 + o(1))e^{-L^2/25}\Exp_m X_\sigma$.
\end{proposition}

\begin{proof}
Use the single tilt $\theta = \theta_\sigma$ across all $i$, and denote tilted parameters by $\tilde{p}, \tilde{q}, \tilde{\ell}, \tilde{x} := \tilde{q}^\sigma$, and $\tilde{\lambda} := (n - \sigma)\tilde{x}$; each is $(1 + o(1))$ times its untilted counterpart. Fix $t = \sigma - i$ with $t \ge \frac{3}{4}s$, and put $x' := \tilde{x}\tilde{q}^{-i} \le \tilde{q}^{3s/4} \to 0$ and $N' := n - t$. Under $\Prob_\theta$, $|R(T)| \sim \Bin(N', x')$. For every $0 \le b \le N'$, $(1 - x')^{N'-b}(x')^b = (1 - x')^{n-\sigma}(1 - x')^{i-b}(x')^b \le (1 - x')^{n-\sigma}(2x')^b$ (since $x' \to 0$ implies $(1-x')^{-1} \le 2$ and $1 - x' \le 1$). Using $1 - x' \le (1 - \tilde{x})(1 - (x' - \tilde{x})) \le (1 - \tilde{x})e^{-(x' - \tilde{x})}$ and $\binom{n}{t} \le \binom{n}{\sigma}$, Lemma~\ref{lem:transfer}(a) bounds the expected number of $t$-sets $T$ with $|R(T)| \le a$ in $G(n,m)$ by
\[
(1 + o(1))\Bigl[\binom{n}{\sigma}(1 - \tilde{x})^{n-\sigma} e^{K(\theta)}\Bigr]\,e^{-M} \sum_{b=0}^{a} \binom{N'}{b}(2x')^b, \qquad M := \tilde{\lambda}(\tilde{q}^{-i} - 1) \ge i\tilde{\ell}\tilde{\lambda} \ge M_0 := \frac{i L^2}{25},
\]
using $\ell\Lambda \ge L^2/17$ and $\lambda \ge 0.9\Lambda$ from \eqref{eq:G1}. By Proposition~\ref{prop:M1}, the bracket equals $(1 + o(1))\Exp_m X_\sigma \le 2 e^\omega$. Setting $a = 0$, $i = 1$ gives $\Exp_m X_{\sigma-1} \le (1 + o(1))e^{-L^2/25}\Exp_m X_\sigma$.

For $1 \le a \le M_0$, note that $N' x' \le 1.1(M + \tilde{\lambda}) \le 1.1 M(1 + 1/(i\tilde{\ell}))$, and $\binom{N'}{b}(2x')^b \le (2e N' x'/b)^b \le (6M(1 + 1/(i\tilde{\ell}))/a)^a$ for all $b \le a$ (as $2e \cdot 1.1 < 6$). The logarithm of the upper bound is thus at most
\[
1 + \omega + \ln(a + 1) - M + a \ln\Bigl(\frac{6M(1 + 1/(i\tilde{\ell}))}{a}\Bigr),
\]
which is decreasing in $M \ge a$, so we may substitute $M = M_0$. When $a = Ai$, the last logarithm is at most $2L$, giving exponent $-iL^2/25 + O(iL)$. When $a = 32 i L^{3/2}$ and $i \ge 1/(40p)$, we have $1 + 1/(i\tilde{\ell}) \le 42$, the last logarithm is at most $\ln L$, and the exponent is $-iL^2/25 + O(iL^{3/2}\ln L)$. Summing over $i \ge 1$ proves \eqref{eq:G2}. Finally, since every subset of size $s - 2$ fails to dominate whp, monotonicity gives $\gdom(G(n,m)) \ge s - 1$ whp.
\end{proof}

\subsection{The Second Moment \texorpdfstring{\eqref{eq:M2}}{(M2)} and Pinned Pairs \texorpdfstring{\eqref{eq:M3}}{(M3)}}
\label{subsec:m3}

\begin{proposition}[Second moment in $G(n,m)$ \eqref{eq:M2}]\label{prop:M2}
Assume \eqref{eq:star} and let $t \in \{\sigma, s\}$. Then
\begin{equation}\label{eq:M2}
\Exp_m[X_t^2] \le \bigl(1 + o(1)\bigr)(\Exp_m X_t)^2 + O(\Exp_m X_t).
\tag{M2}
\end{equation}
\end{proposition}

\begin{proof}
Let $\theta_1 := \theta_t < 0$. For $t$-sets $T, T'$ with $|T \cap T'| = r$, put $Q_r := \Prob_m[A_T \cap A_{T'}]$ and $Q := \Prob_m[A_T] = (1 + o(1))e^{F_t(\theta_1)}$. We must bound $\sum_{r=0}^{t-1} h_r Q_r/Q^2$ (the diagonal term $r = t$ contributes $\Exp_m X_t$). Each event $A_T \cap A_{T'}$ depends on at most $2tn$ pairs, so $f/N = O(t/n) \to 0$ and Lemma~\ref{lem:transfer}(a) loses only a factor $1 + o(1)$.

\emph{Tilting twice as far.} Denote parameters at $2\theta_1$ by hats: $\hat{p} := p_{2\theta_1}$, $\hat{q} := q_{2\theta_1}$, $\hat{\ell} := \ln(1/\hat{q})$, $\hat{z} := \hat{q}^t$, and let $a, b$ be the quantities of Lemma~\ref{lem:pair}(a) evaluated at $\hat{p}$. Applying Lemma~\ref{lem:transfer}(a) at $\theta = 2\theta_1$ and Lemma~\ref{lem:pair}(a), for every $0 \le r < t$,
\begin{equation}\label{eq:Qr-ratio}
\frac{Q_r}{Q^2} \le \bigl(1 + o(1)\bigr)\,\exp\bigl(\calE + b + a(\hat{q}^{-r} - 1)\bigr), \qquad \calE := 2g_t(2\theta_1) - 2g_t(\theta_1) + K(2\theta_1) - 2K(\theta_1).
\end{equation}

\emph{Claim (Three-way cancellation).} With $\mu = t^2/n$,
\[
\calE \le -2 t^2 \hat{z}^2 p + o(1), \qquad b \le t^2 \hat{z}^2 p + o(1), \qquad a\mu\hat{\ell} \le t^2 \hat{z}^2 p + o(1).
\]
\emph{Proof of Claim.} Recall $\hat{z} = O(L^2/(np))$, $t \le 1.1L/p$, and $|\theta_1| = O(\delta_0)$. By Taylor expansion using $g_t'(\theta_1) = -K'(\theta_1)$ and $|g_t''| = O(L^4/p)$,
\[
2g_t(2\theta_1) - 2g_t(\theta_1) = 2\theta_1 g_t'(\theta_1) + O(\theta_1^2 L^4/p) = -2V\theta_1^2 + O(V|\theta_1|^3 + \theta_1^2 L^4/p),
\]
while \eqref{eq:K-taylor} gives $K(2\theta_1) - 2K(\theta_1) = V\theta_1^2 + O(V|\theta_1|^3)$. Hence $\calE = -V\theta_1^2 + O(V|\theta_1|^3 + \theta_1^2 L^4/p)$, and the error is $O(L^{10}/(n^4 p^5)) \to 0$. Moreover, $V\theta_1^2 = g_t'(\theta_1)^2/V + O(V|\theta_1|^3)$, and writing $z_1 := q_{\theta_1}^t = \hat{z}(1 + O(L\delta_0))$ and $p_{\theta_1} = p(1 + O(\delta_0))$, \eqref{eq:g-derivs} gives
\[
\frac{g_t'(\theta_1)^2}{V} \ge \frac{(n-t)^2 t^2 p^2 z_1^2}{Npq}\bigl(1 - O(\delta_0)\bigr) \ge 2 t^2 \hat{z}^2 p\bigl(1 - O(t/n + L\delta_0)\bigr),
\]
using $(n-t)^2/N \ge 2(1 - 2t/n)$ and $q \le 1$. Next, since $1/\hat{q} = 1 + \hat{p}/\hat{q} \le 1 + 2\hat{p}$ and $\hat{\ell} = -\ln(1 - \hat{p}) \le \hat{p}(1 + \hat{p})$ hold \emph{globally on $(0, 1/2]$}, we obtain uniformly across all $p \le 1/2$:
\[
b = \frac{t^2 \hat{z}^2 \hat{p}}{\hat{q}(1 - \hat{z})^2} \le t^2 \hat{z}^2 p\bigl(1 + O(p + \hat{z} + \delta_0)\bigr), \qquad
a\mu\hat{\ell} = \frac{t^2 \hat{z}^2 \hat{\ell}}{(1 - \hat{z})^2} \le t^2 \hat{z}^2 p\bigl(1 + O(p + \hat{z} + \delta_0)\bigr).
\]
Every relative error vanishes: $t^2 \hat{z}^2 p = O(L^6/(n^2 p^3))$; multiplied by $t/n$ or $\hat{z}$ it is $O(L^8/(n^3 p^4))$; multiplied by $L\delta_0$ it is $O(L^{10}/(n^4 p^5))$; and multiplied by $p$ it is $O(L^6/(n^2 p^2)) = O(L^6 n^{-1/2}) \to 0$. This proves the Claim; in particular $\calE + b \le o(1)$.

We now split $0 \le r < t$ into four ranges.

\emph{Range A: $0 \le r \le 1/\hat{\ell}$.} Here $\hat{q}^{-r} - 1 = e^{\hat{\ell}r} - 1 \le \hat{\ell}r + \hat{\ell}^2 r^2$. Set $R := 8\mu + L$. Recall $a = O(L^4/(np^2))$, $a\hat{\ell} = O(L^4/(np)) \to 0$, and $\mu = O(L^2/(np^2))$.
\begin{itemize}[nosep]
\item For $r \le R$: $a\hat{\ell}^2 r^2 = O((L^4/n)(L^4/(n^2 p^4) + L^2)) = O(L^8/(n^3 p^4) + L^6/n) \to 0$. By Lemma~\ref{lem:overlaps}, $\sum_r h_r e^{a\hat{\ell}r} \le \exp(\mu(e^{a\hat{\ell}} - 1)) \le \exp(\mu a\hat{\ell} + \mu(a\hat{\ell})^2)$, where the decisive residual is
\[
\mu(a\hat{\ell})^2 = O\Bigl(\frac{L^{10}}{n^3 p^4}\Bigr) = O\Bigl(\frac{1}{L}\Bigr) \to 0.
\]
\item For $R < r \le 1/\hat{\ell}$: by Lemma~\ref{lem:overlaps}, $h_r \le (e\mu/r)^r \le (e/8)^r \le e^{-r}$, while $a\hat{\ell}r + a\hat{\ell}^2 r^2 \le 2a\hat{\ell}r \le r/2$, so these terms sum to $O(e^{-L/2})$.
\end{itemize}
Combining both subranges with the Claim, Range~A contributes at most
\[
\bigl(1 + o(1)\bigr)e^{\calE + b}\bigl(e^{a\mu\hat{\ell} + o(1)} + o(1)\bigr) \le 1 + o(1),
\]
since $\calE + b + a\mu\hat{\ell} \le (-2 + 1 + 1)t^2\hat{z}^2 p + o(1) = o(1)$.

\emph{Range B: $1/\hat{\ell} < r \le t/2$.} Since $\mu\hat{\ell} = O(L^2/(np)) = O(n^{-1/4} L^{-3/4})$, Lemma~\ref{lem:overlaps} gives $h_r \le (e\mu\hat{\ell})^r \le n^{-r/5}$. Meanwhile $a\hat{q}^{-r} \le a\hat{z}^{-1/2} = O(n\hat{z}^{3/2}) = O(L^3 n^{-1/2} p^{-3/2}) = o(rL)$, because $rL > L/\hat{\ell}$ and $L^2/\sqrt{np} \to 0$. Using $\calE + b \le o(1)$, the terms sum to $o(1)$.

\emph{Range C: $t/2 < r \le t - 1/\hat{\ell}$.} Put $u := t - r$ and $J := \ln(n/t) \ge L/4$. Here $h_r \le 2^t (t/n)^r$, $a\hat{q}^{-r} = (1 + o(1))n\hat{z}\hat{q}^u$, $n\hat{z} \le 2.2\Lambda_t$, and $\Lambda_t \le t(J + 1)$. Hence
\[
\ln\bigl(h_r e^{a\hat{q}^{-r}}\bigr) \le 4t - J\bigl(t - u - 2.3 t e^{-\hat{\ell}u}\bigr).
\]
The bracket is concave in $u$: at $u = 1/\hat{\ell} \le 5t/L$ it is at least $(1 - 2.3/e)t - o(t) \ge 0.15t$, and at $u = t/2$ it is at least $0.5t - o(t)$ (since $e^{-\hat{\ell}t/2} \le e^{-L/9}$). Every term is at most $e^{-tL/40}$, summing to $o(1)$.

\emph{Range D: $1 \le u = t - r < 1/\hat{\ell}$.} Switch back to the single tilt $\theta_1$ and apply Lemma~\ref{lem:transfer}(a) together with Lemma~\ref{lem:pair}(b):
\[
Q_r \le (1 + o(1))\,Q \cdot \exp\bigl(-(n - 2t)z_1(1 - q_{\theta_1}^u)\bigr).
\]
Here $z_1 \ge q^t$, $n q^t \ge 0.45\Lambda$ by \eqref{eq:G1}, and $1 - q_{\theta_1}^u \ge 0.62\ell u$ (since $\ell u \le 1 + o(1)$), so the exponent is at most $-0.27 u \ell \Lambda \le -u L^2/63$. Because there are at most $\binom{n}{t} n^{2u}$ ordered pairs with overlap $t - u$, Range~D contributes at most $(1 + o(1))\Exp_m X_t \sum_{u \ge 1} e^{2uL - uL^2/63} = o(\Exp_m X_t)$.

Adding the diagonal $r = t$ ($\Exp_m X_t$) completes the proof of \eqref{eq:M2}.
\end{proof}

\begin{proposition}[Pinned pairs in $G(n,m)$ \eqref{eq:M3}]\label{prop:M3}
Assume \eqref{eq:star}. Let $\calB$ be the family of $\sigma$-sets $T$ with $|R(T)| = 1$, and for each $w \in [n]$ let $m_w := |\{T \in \calB : R(T) = \{w\}\}|$. Then
\begin{equation}\label{eq:M3}
\Exp_m |\calB| = \bigl(1 + o(1)\bigr)\lambda\,\Exp_m X_\sigma \qquad \text{and} \qquad \Exp_m \sum_{w=1}^{n} m_w(m_w - 1) = O\Bigl(\frac{e^{2\omega}\Lambda^2}{n}\Bigr).
\tag{M3}
\end{equation}
\end{proposition}

\begin{proof}
The first identity follows directly from Proposition~\ref{prop:M1} with $k = 1$ and $k = 0$: their ratio is $x/(1-x) = (1+o(1))x$, and there are $n - \sigma$ choices for the missed vertex $w$.

For the second bound, fix distinct $\sigma$-sets $T, T'$ with $|T \cap T'| = r < \sigma$ and $w \notin T \cup T'$. Both sets miss exactly $w$ if and only if $w$ has no neighbor in $T \cup T'$ (which has $\Prob_\theta$-probability $q_\theta^{2\sigma - r}$) and independently $T, T'$ both dominate the induced graph on $[n] \setminus \{w\}$. Repeat the proof of Proposition~\ref{prop:M2} with $t = \sigma$. At tilt $2\theta_1$, Lemma~\ref{lem:pair}(a) on $n - 1$ vertices yields \eqref{eq:Qr-ratio} multiplied by $(1 - \hat{z})^{-2}\hat{q}^{2\sigma - r} = (1 + o(1))\hat{z}^2 \hat{q}^{-r}$. In Range~A, $\hat{q}^{-r} \le e$; in Range~B, $\hat{q}^{-r} \le 2^r$ (since $\hat{p} \le p \le 1/2$), absorbed by $n^{-r/5}$; in Range~C, $\hat{q}^{-r} \le 1/\hat{z} \le n$, absorbed by $e^{-\sigma L/40}$ (as $\sigma \to \infty$). Summing over $w$ and Ranges~A--C yields at most $O(n\hat{z}^2(\Exp_m X_\sigma)^2) = O(e^{2\omega}\Lambda^2/n)$. In Range~D at tilt $\theta_1$, dropping $q_{\theta_1}^{2\sigma-r} \le 1$ gives $O(n e^\omega \sum_{u \ge 1} e^{2uL - uL^2/63})$, smaller than any negative power of~$n$.
\end{proof}

\subsection{Proof of Theorem~\ref{thm:main-gnm}}
\label{subsec:thm2-proof}

\begin{proof}[Proof of Theorem~\ref{thm:main-gnm}]
\emph{Case 1: $p = m/N \le 1/2$.} Since $m \ge n^{5/4}L^3$, we have $p \ge 2L^3 n^{-3/4}$, so \eqref{eq:star} holds. By Proposition~\ref{prop:G2}, $\gdom(G(n,m)) \ge s - 1$ whp. Since $\Exp_m X_s \ge e^\omega \to \infty$, Proposition~\ref{prop:M2} and Chebyshev's inequality give $\Prob_m[X_s = 0] \le \Var_m(X_s)/(\Exp_m X_s)^2 \to 0$, so $\gdom(G(n,m)) \le s$ whp.

\emph{Case 2: $p = m/N > 1/2$.} If $N - m < n/2$, then by pigeonhole some vertex has no non-neighbor, so $\gdom(G(n,m)) = 1$ deterministically and we set $s = 1$. Assume now that $q = (N - m)/N \ge 1/n$. Define the binomial first-moment exponent $\varphi_t := \Lambda_t + (n-t)\ln(1 - q^t)$ and let $s = s(n,m)$ be the least $t \ge 1$ with $\varphi_t \ge \omega$; set $\sigma := s - 1$. At $t_0 = \lceil L/\ell \rceil$ we have $q^{t_0} \le 1/n$ and $\varphi_{t_0} \ge L - 2 \ge \omega$, so $s \le L/\ell + 1 = O(L)$.

\emph{Lower bound $\gdom(G(n,m)) \ge s - 1$.} This is trivial for $\sigma \le 1$. If $\sigma \ge 2$, then $\varphi_\sigma < \omega$ gives $-(n-\sigma)\ln(1 - q^\sigma) > \Lambda_\sigma - \omega$. By convexity of $-\ln(1 - u)$, $-\ln(1 - q^{\sigma-1}) \ge -q^{-1}\ln(1 - q^\sigma) \ge -2\ln(1 - q^\sigma)$. Thus the expected number of dominating $(\sigma-1)$-sets in $G(n,p)$ is at most $\exp(\Lambda_\sigma - 2(\Lambda_\sigma - \omega)) = e^{2\omega - \Lambda_\sigma} = O(e^{2\omega}/n^2)$. By Lemma~\ref{lem:transfer}(c), in $G(n,m)$ this expectation is $O(e^{2\omega}/n) \to 0$, so $\gdom(G(n,m)) \ge \sigma$ whp.

\emph{Upper bound $\gdom(G(n,m)) \le s$.} Put $q_+ := q + \sqrt{q}(\ln L)/n$ and $p_- := 1 - q_+$. In $G(n,p_-)$, the number of non-edges has mean $N q_+ = (N - m) + \frac{1}{2}(1 - 1/n)n\sqrt{q}\ln L$ and standard deviation $O(n\sqrt{q})$, so whp $G(n,p_-)$ has at least $N - m$ non-edges (i.e., at most $m$ edges). Coupling $G(n,p_-) \subseteq G(n,m)$ whp, it suffices to show $\gdom(G(n,p_-)) \le s$ whp. Since $s(\ln L)/(n\sqrt{q}) \to 0$, we have $q_+^s = (1 + o(1))q^s$. Because $(n-s)q^s \le \Lambda_s \le sL$, passing from $p$ to $p_-$ lowers $\varphi_s$ by at most $O(n \cdot s(q^s/q)\cdot \sqrt{q}(\ln L)/n) = O(s^2 L(\ln L)/(n\sqrt{q})) = o(1)$ (as $q \ge 1/n$). Hence $\Exp_{p_-} X_s \ge (1 - o(1))e^\omega \to \infty$.

Finally, apply Lemma~\ref{lem:pair}(a) in $G(n,p_-)$; abuse notation slightly and write $q := q_+ \le 0.51$ and $z := q^s$, so $nz \le 1.01 sL$. The inside term satisfies $b = O(s^2 z^2/q) = O(s^4 L^2/n) \to 0$ (as $q \ge 1/n$). For $1 \le r \le s - 1$, the outside exponent is $a(q^{-r} - 1) \le (1 + o(1))nz q^{s-r} \le 1.02 sL q^{s-r}$. We claim that $s q^{s-r} \le 0.8 r$ for all $1 \le r \le s - 1$ when $s \ge 2$: for $s = 2$, $r = 1$, $2q \le 2\sqrt{2.1L/n} \to 0$; for $s \ge 3$, $r \mapsto s q^{s-r}$ is convex while $0.8r$ is linear, so it suffices to check the endpoints $r = s - 1$ ($0.51 s \le 0.8(s-1)$) and $r = 1$ ($s \cdot 0.51^{s-1} \le 0.79$). Thus by Lemma~\ref{lem:overlaps},
\[
\sum_{r=1}^{s-1} h_r e^{a(q^{-r} - 1)} \le \sum_{r=1}^{s-1} \Bigl(\frac{e s^2}{n} \cdot n^{0.82}\Bigr)^r = \sum_{r=1}^{s-1} (e s^2 n^{-0.18})^r \to 0.
\]
The $r = 0$ term is at most $e^b = 1 + o(1)$ and $r = s$ gives $1/\Exp_{p_-} X_s \to 0$, so Chebyshev yields $\gdom(G(n,p_-)) \le s$ whp.
\end{proof}

\section{Single-Set Cover-Free Reception: Theorems~\texorpdfstring{\ref{thm:E0}}{E0} and~\texorpdfstring{\ref{thm:E}}{E}}
\label{sec:cfr}

We now introduce the deterministic single-set mechanism that translates structural properties of $H$ into Vizing's conjecture \eqref{eq:vizing} against every partner graph $G$.

\subsection{Weighted Cover-Free Reception}

Let $H$ be a finite graph with $\gdom = \gdom(H) \ge 1$. For a nonempty set $S \subseteq V(H)$, define its \emph{common-dominator focus} $F(S) := \{h \in V(H) : S \subseteq N_H[h]\}$, and for any row $T \subseteq V(H)$ define the \emph{cover-free reception ($\CFR$) price}
\[
p(T; S) := \begin{cases}
2 & \text{if } T \cap S \ne \emptyset,\\
0 & \text{if } T \cap S = \emptyset \text{ and } S \not\subseteq N_H[T],\\
2 & \text{if } T \cap S = \emptyset,\ S \subseteq N_H[T], \text{ and } F(S) \subseteq N_H[T],\\
1 & \text{if } T \cap S = \emptyset,\ S \subseteq N_H[T], \text{ and } F(S) \not\subseteq N_H[T].
\end{cases}
\]

\begin{proposition}[Weighted $\CFR$]\label{prop:cfr}
If a random nonempty subset $S \subseteq V(H)$ satisfies
\begin{equation}\label{eq:cfr}
\Exp\bigl[p(T; S)\bigr] \le \frac{2|T|}{\gdom(H)} \qquad \text{for every } T \subseteq V(H) \text{ with } |T| < \gdom(H),
\tag{$\CFR$}
\end{equation}
then $\gdom(G \Boxprod H) \ge \gdom(G)\gdom(H)$ for every finite graph $G$.
\end{proposition}

\begin{proof}
Because $p(T; S) \le 2$ identically, \eqref{eq:cfr} holds trivially for $|T| \ge \gdom(H)$ as well. Let $D \subseteq V(G) \times V(H)$ be a dominating set of $G \Boxprod H$, with row slices $D_g := \{h \in V(H) : (g, h) \in D\}$. Fix any nonempty $S \subseteq V(H)$ and put
\begin{gather*}
A := \{g \in V(G) : p(D_g; S) \ge 1\} = \{g : D_g \cap S \ne \emptyset \text{ or } S \subseteq N_H[D_g]\}, \\
C := \{g \in A : p(D_g; S) = 2\}.
\end{gather*}
We claim that $2\gdom(G) \le |A| + |C| = \sum_{g \in V(G)} p(D_g; S)$:
\begin{itemize}[nosep]
\item If $g \notin A$, then some $x \in S$ lies outside $N_H[D_g]$. Since $D$ dominates $(g, x)$, some $g' \in N_G(g)$ has $x \in D_{g'}$, so $D_{g'} \cap S \ne \emptyset$ and hence $g' \in C$.
\item If $g \in A \setminus C$, then some $h \in F(S)$ lies outside $N_H[D_g]$. Since $D$ dominates $(g, h)$, some $g' \in N_G(g)$ has $h \in D_{g'}$, whence $S \subseteq N_H[h] \subseteq N_H[D_{g'}]$ and thus $g' \in A$.
\end{itemize}
Let $I$ be a maximal independent set of $G[A \setminus C]$. By maximality, every $g \in A \setminus C$ lies in $N_G[I]$, while every $g \notin A$ has a neighbor in $C$, so $I \cup C$ dominates $G$. Conversely, every $g \in I \subseteq A \setminus C$ has a neighbor in $A$, which cannot lie in $I$ (as $I$ is independent), hence lies in $A \setminus I$; and every $g \notin A$ has a neighbor in $C \subseteq A \setminus I$. Thus $A \setminus I$ also dominates $G$. Therefore
\[
2\gdom(G) \le |I \cup C| + |A \setminus I| = |A| + |C| = \sum_{g \in V(G)} p(D_g; S).
\]
Taking expectation over $S$ and applying \eqref{eq:cfr} to each $D_g$ gives $2\gdom(G) \le \frac{2}{\gdom(H)}\sum_{g \in V(G)} |D_g| = \frac{2|D|}{\gdom(H)}$.
\end{proof}

For a singleton column $S = \{v\}$, we have $F(\{v\}) = N_H[v]$. Hence $p(T; \{v\})$ equals $2$ if $v \in T$, $0$ if $v \in R(T)$, $1$ if $v \in N_H(T) \setminus T$ has a neighbor in $R(T)$, and $2$ if $v \in N_H(T) \setminus T$ is \emph{blocked} ($N_H[v] \subseteq N_H[T]$).

For a graph $H$ on $n$ vertices with maximum degree $\Delta$ and $\gdom = \gdom(H)$, write $b_v := d_H(v) + 2$, $b := \Delta + 2$, and for any $T \subseteq V(H)$ define the number of blocked vertices and the neighborhood overlap:
\[
k(T) := \bigl|\{v \in N_H(T) \setminus T : N_H[v] \subseteq N_H[T]\}\bigr|, \qquad m(T) := \sum_{v \in N_H(T) \setminus T}\bigl(|N_H(v) \cap T| - 1\bigr) \ge 0.
\]
Call a vertex $w \in V(H)$ a \emph{pin} if there exists a $(\gdom-1)$-set $T$ with $R(T) = \{w\}$. Let $W$ denote the set of all pins, and for each $w \in W$ let $T^w := \bigcup\{T : |T| = \gdom - 1,\ R(T) = \{w\}\}$. Note that $w \notin T^w$, and because $N_H(R(T)) \cap T = \emptyset$, we have $N_H(w) \cap T = \emptyset$ whenever $R(T) = \{w\}$.

\subsection{The Pin-Free Deterministic Criterion (Theorem~\ref{thm:E0})}

\begin{theorem}[Pin-free criterion, Theorem~$\mathrm{E}_0$]\label{thm:E0}
Let $H$ be a graph on $n$ vertices with $\gdom = \gdom(H) \ge 2$, $b = \Delta(H) + 2$, and let $\rho \in (0, 1/40]$. Suppose:
\begin{enumerate}[label=\textup{(A\arabic*)},nosep]
\setcounter{enumi}{1}
\item $\gdom b \ge 80n$;
\setcounter{enumi}{3}
\item $|N_H[x] \cup N_H[y]| \ge 1.2 b$ for all distinct $x, y \in V(H)$;
\item \emph{(No pins)} $|R(T)| \ge 2$ whenever $|T| = \gdom - 1$;
\item $|R(T)| \ge 4(\gdom - |T|)/\rho$ whenever $2 \le \gdom - |T| \le \gdom/5$;
\item $|R(T)| \ge 8\gdom/\rho$ whenever $\gdom/10 < |T| \le 4\gdom/5$;
\item $|R(T)| \ge (2\gdom/\rho)\ln(8\gdom/\rho)$ whenever $1 \le |T| \le \gdom/10$;
\item $k(T) \le m(T) + \rho b|T|/8$ whenever $1 \le |T| \le \gdom/10$.
\end{enumerate}
Then $\gdom(G \Boxprod H) \ge \gdom(G)\gdom(H)$ for every finite graph $G$.
\end{theorem}

Note that Theorem~\ref{thm:E0} requires no minimum-degree lower bound, no pin parameters, and no conditioning of the background set $S_0$.

\begin{proof}
Set $\alpha := 2(1-\rho)n/(\gdom b) \le 1/40$ (by (A2)) and $\kappa := \rho/(2\gdom)$. Define a random nonempty set $S \subseteq V(H)$ as follows:
\begin{itemize}[nosep]
\item with probability $\alpha$, choose $S = \{v\}$ for a uniformly random vertex $v \in V(H)$;
\item with probability $1 - \alpha$, draw $\widetilde{S} \subseteq V(H)$ by including each vertex independently with probability $\kappa$, and set $S := \widetilde{S}$ if $\widetilde{S} \ne \emptyset$, or $S := V(H)$ if $\widetilde{S} = \emptyset$.
\end{itemize}
By Proposition~\ref{prop:cfr}, it suffices to verify $\Exp[p(T; S)] \le 2|T|/\gdom$ (equivalently, expected \emph{saving} $\Exp[2 - p(T;S)] \ge 2(\gdom - |T|)/\gdom$) for all $T$ with $1 \le |T| < \gdom$ (the case $T = \emptyset$ has $p(\emptyset; S) = 0$).

\emph{Case 1: $1 \le |T| \le \gdom/10$.} For the singleton component, observing that
\[
\sum_{u \in T} d_H(u) \ge \sum_{v \in N_H(T) \setminus T} |N_H(v) \cap T| = |N_H(T) \setminus T| + m(T),
\]
we have
\[
\frac{\alpha}{n}\bigl(2|T| + |N_H(T) \setminus T| + k(T)\bigr) \le \frac{\alpha}{n}\Bigl(\sum_{u \in T} b_u - m(T) + k(T)\Bigr) \le \frac{2(1-\rho)|T|}{\gdom} + \frac{\rho |T|}{4\gdom},
\]
using $(\alpha/n)b_u \le (\alpha/n)b = 2(1-\rho)/\gdom$ and (A9). For the $S_0$-component, $p(T; S) > 0$ implies either $\widetilde{S} \cap T \ne \emptyset$ (probability $\le \kappa|T|$) or $\widetilde{S} \cap R(T) = \emptyset$ (which includes the event $\widetilde{S} = \emptyset$, and has probability $(1 - \kappa)^{|R(T)|} \le e^{-\kappa|R(T)|} \le \rho/(8\gdom)$ by (A8)). Multiplying by price at most $2$ yields
\[
\Exp[p(T; S)] \le \frac{2(1-\rho)|T|}{\gdom} + \frac{\rho|T|}{4\gdom} + 2\kappa|T| + \frac{\rho}{4\gdom} = \frac{2|T|}{\gdom} - \frac{3\rho|T|}{4\gdom} + \frac{\rho}{4\gdom} \le \frac{2|T|}{\gdom}.
\]

\emph{Case 2: $\gdom/10 < |T| \le 4\gdom/5$.} The price is positive only on the singleton event (probability $\alpha \le 1/40$), on $\{\widetilde{S} \cap T \ne \emptyset\}$ (probability $\le \kappa \cdot 4\gdom/5 = 2\rho/5 \le 1/100$), or on $\{\widetilde{S} \cap R(T) = \emptyset\}$ (probability $\le e^{-\kappa|R(T)|} \le e^{-4}$ by (A7)). Thus $\Exp[p(T;S)] \le 2(0.025 + 0.01 + e^{-4}) < 0.11 < 0.20 < 2|T|/\gdom$.

\emph{Case 3: $|T| = \gdom - 1$.} By (A5), choose distinct $x, y \in R(T)$. Since $N_H(R(T)) \cap T = \emptyset$, every $v \in N_H[x] \cup N_H[y]$ lies outside $T$ and either lies in $R(T)$ (singleton saving $2$) or has a neighbor in $R(T)$ (singleton saving $1$). Hence the singletons alone save at least $(\alpha/n)|N_H[x] \cup N_H[y]| \ge (\alpha/n)(1.2b) = 2.4(1-\rho)/\gdom \ge 2/\gdom$ by (A4).

\emph{Case 4: $2 \le j := \gdom - |T| \le \gdom/5$.} Put $x := j/\gdom \le 1/5$. Because $T$ and $R(T)$ are disjoint, independently $\Prob[\widetilde{S} \cap T = \emptyset] = (1-\kappa)^{|T|} \ge 1 - \kappa\gdom = 1 - \rho/2 \ge 79/80$ and, by (A6), $\Prob[\widetilde{S} \cap R(T) \ne \emptyset] \ge 1 - e^{-\kappa(4j/\rho)} = 1 - e^{-2x} \ge 1.64 x$. On the intersection of both events, $\widetilde{S} \ne \emptyset$, $\widetilde{S} \cap T = \emptyset$, and $\widetilde{S} \not\subseteq N_H[T]$, so $p(T; S) = 0$ and the saving is $2$. The expected saving is therefore at least $2(1-\alpha)(79/80)(1.64x) \ge 2(39/40)(79/80)(1.64x) > 3x \ge 2x$.
\end{proof}

\subsection{The Pinned Deterministic Criterion (Theorem~\ref{thm:E})}

When pins are present ($W \ne \emptyset$), singletons save $(\alpha/n)b_w$ on a pinned row $T$ with $R(T) = \{w\}$ and simultaneously cost \emph{exactly} $(\alpha/n)b_w$ on the singleton row $\{w\}$ (because every neighbor of $w$ has a neighbor in $T \subseteq R(\{w\})$, so $k(\{w\}) = 0$). Adding one dedicated column per pin closes the remaining gap $2/\gdom - \alpha b_w/n$ exactly, one pin at a time.

\begin{theorem}[Pinned criterion, Theorem~$\mathrm{E}$]\label{thm:E}
Let $H$ be a graph on $n$ vertices with $\gdom = \gdom(H)$, $b_v = d_H(v)+2$, $b = \Delta(H)+2$. Let $\rho \in (0, 1/40]$ and let $J, t_1 \ge 1$ be integers. Suppose:
\begin{enumerate}[label=\textup{(E\arabic*)},nosep]
\item $b_v \ge (1-\rho)b$ for every $v \in V(H)$;
\item $\gdom b \ge 80n$;
\item $|W| \le \gdom/(80\rho)$;
\item $|N_H[R']| \ge 1.2\,j\,b$ for every $R' \subseteq V(H)$ with $|R'| = 2j$, $1 \le j \le J$;
\item $|R(T)| \ge 2(\gdom - |T|)$ whenever $2 \le \gdom - |T| \le J$;
\item $|R(T)| \ge 16(\gdom - |T|)/\rho$ whenever $J < \gdom - |T| \le \gdom/5$;
\item $|R(T) \setminus W| \ge 8\gdom/\rho$ whenever $\gdom/10 < |T| \le 4\gdom/5$;
\item for every $T \subseteq V(H)$ with $|T| \le \gdom/10$ (including $T = \emptyset$), both $|R(T) \setminus W|$ and $|R(T) \setminus (W \cup T^w)|$ (for all $w \in W$) are at least $2\gdom(t_1+3)\ln(n+1)/\rho$ if $|T| < t_1$, and at least $6\gdom\ln(n+1)/\rho$ if $|T| \ge t_1$;
\item for every $T$ with $1 \le |T| \le \gdom/10$: $k(T) \le m(T)$ if $|T| < t_1$, and $k(T) < m(T)$ if $|T| \ge t_1$.
\end{enumerate}
Then $\gdom(G \Boxprod H) \ge \gdom(G)\gdom(H)$ for every finite graph $G$.
\end{theorem}

\begin{proof}
Note first that (E2) implies $n \ge 79$ and $\gdom \ge 79$ (since $b \le n + 1$ and $\gdom \le n$). Set $\alpha := 2(1-\rho)n/(\gdom b) \le 1/40$, and for each $w \in W$ put $\pi_w := 1/\gdom - \alpha b_w/(2n)$. By (E1), $\rho/\gdom \le \pi_w \le 2\rho/\gdom$, so $\sum_{w \in W} \pi_w \le |W|(2\rho/\gdom) \le 1/40$ by (E3).

Let $\widetilde{S}_0 \subseteq V(H) \setminus W$ contain each vertex independently with probability $\kappa := \rho/(2\gdom)$. Define the bad event $\calF$ that there exists $T$ with $|T| < t_1$ and $|T| \le \gdom/10$ such that either $\widetilde{S}_0 \subseteq N_H[T]$ or $\widetilde{S}_0 \subseteq N_H[T] \cup T^w$ for some $w \in W$. By (E8), each fixed pair $(T, w)$ (or $(T, \text{none})$) contributes at most $\exp(-\kappa \cdot 2\gdom(t_1+3)\ln(n+1)/\rho) = (n+1)^{-t_1-3}$. Because $\sum_{t=0}^{t_1-1}\binom{n}{t}(|W|+1) \le (n+1)^{t_1}$, a union bound gives $\Prob[\calF] \le (n+1)^{-3}$. Let $S_0$ have the law of $\widetilde{S}_0$ conditioned on $\calF^c$. Because $T = \emptyset$ is included in $\calF$, $S_0$ is nonempty surely, $S_0 \cap W = \emptyset$, and every $u \notin W$ satisfies $\Prob[u \in S_0] \le \kappa/(1 - (n+1)^{-3}) \le 2\kappa = \rho/\gdom$.

Define the random nonempty set $S$ by choosing:
\begin{itemize}[nosep]
\item $\{v\}$ for uniform $v \in V(H)$, with total probability $\alpha$;
\item $\{w\} \cup (S_0 \setminus T^w)$, with probability $\pi_w$ for each $w \in W$;
\item $S_0$, with the remaining probability $\beta_0 := 1 - \alpha - \sum_{w \in W}\pi_w \ge 0.95$.
\end{itemize}
We verify \eqref{eq:cfr} across five cases covering all $1 \le |T| < \gdom$ ($T = \emptyset$ has price $0$).

\emph{Case 1: $1 \le |T| \le \gdom/10$.} As in Theorem~\ref{thm:E0}, singletons cost at most $(\alpha/n)(\sum_{u \in T} b_u - m(T) + k(T))$. Non-singleton columns meet $T$ with probability at most $\sum_{w \in T \cap W} \pi_w + |T \setminus W|\rho/\gdom$ (because $S_0$ contains no vertex of $W$ and each $u \notin W$ lies in $S_0$ with probability at most $\rho/\gdom$). Summing the per-vertex charges at price~$2$:
\begin{itemize}[nosep]
\item each pin $w \in T \cap W$ is charged $\alpha b_w/n + 2\pi_w = 2/\gdom$ exactly;
\item each non-pin $u \in T \setminus W$ is charged at most $(\alpha b/n) + 2\rho/\gdom = 2(1-\rho)/\gdom + 2\rho/\gdom = 2/\gdom$.
\end{itemize}
It remains to bound the contribution of non-singleton columns $S$ that miss $T$ yet satisfy $S \subseteq N_H[T]$. If $|T| < t_1$, no such column exists because $\calF^c$ holds (for $\{w\} \cup (S_0 \setminus T^w) \subseteq N_H[T]$ implies $S_0 \subseteq N_H[T] \cup T^w$), and $k(T) \le m(T)$ by (E9) finishes. If $|T| \ge t_1$, then by (E8) every unconditioned event $\{\widetilde{S}_0 \subseteq N_H[T]\}$ or $\{\widetilde{S}_0 \subseteq N_H[T] \cup T^w\}$ has probability at most $(n+1)^{-3}$, hence conditional probability at most $2(n+1)^{-3}$, contributing at most $2 \cdot 2(n+1)^{-3} = 4(n+1)^{-3}$ to $\Exp[p(T;S)]$. Meanwhile, by (E9), $m(T) - k(T) \ge 1$, so the singleton overlap saves at least $\alpha/n = 2(1-\rho)/(\gdom b) \ge 1.9/(n(n+1)) > 4(n+1)^{-3}$.

\emph{Case 2: $\gdom/10 < |T| \le 4\gdom/5$.} The price is at most $2(\alpha + \sum_w \pi_w + \Prob[S_0 \cap T \ne \emptyset] + \Prob[S_0 \subseteq N_H[T]])$. Here $\Prob[S_0 \cap T \ne \emptyset] \le |T|(\rho/\gdom) \le 4\rho/5 \le 1/50$, and by (E7), $\Prob[S_0 \subseteq N_H[T]] \le (1 - (n+1)^{-3})^{-1} e^{-\kappa|R(T)\setminus W|} \le 1.01 e^{-4}$. Thus $\Exp[p(T;S)] \le 2(1/40 + 1/40 + 1/50 + 1.01 e^{-4}) < 0.18 < 0.20 < 2|T|/\gdom$.

\emph{Case 3: $|T| = \gdom - 1$ and $R(T) = \{w\}$.} Here $w \in W$ and $T \subseteq T^w$. Singletons save $2$ at $v = w$ and $1$ at every $v \in N_H(w)$ (as $N_H(w) \cap T = \emptyset$), saving $\alpha b_w/n$ in total. The column $\{w\} \cup (S_0 \setminus T^w)$ is disjoint from $T$ (since $w \notin T$ and $T \subseteq T^w$) and not contained in $N_H[T]$ (since $w \in R(T)$), so it has price $0$ and saves $2\pi_w$. The total saving is $\alpha b_w/n + 2\pi_w = 2/\gdom$ exactly.

\emph{Case 4: $1 \le j := \gdom - |T| \le J$ and $|R(T)| \ge 2j$.} By (E5), this covers all rows with $2 \le j \le J$, plus the rows with $j = 1$ and $|R(T)| \ge 2$. Pick $R' \subseteq R(T)$ with $|R'| = 2j$. Every $v \in N_H[R']$ lies outside $T$ and either lies in $R(T)$ or has a neighbor in $R(T)$, so the singletons save at least $(\alpha/n)|N_H[R']| \ge (\alpha/n)(1.2 j b) = 2.4(1-\rho)j/\gdom \ge 2j/\gdom$ by (E4).

\emph{Case 5: $J < j := \gdom - |T| \le \gdom/5$.} Put $x := j/\gdom \le 1/5$. By (E6), either $|R(T) \cap W| \ge 8j/\rho$ or $|R(T) \setminus W| \ge 8j/\rho$.
\begin{itemize}[nosep]
\item If $|R(T) \cap W| \ge 8j/\rho$, then for every $w \in R(T) \cap W$, the column $\{w\} \cup (S_0 \setminus T^w)$ is not contained in $N_H[T]$ and misses $T$ with probability at least $1 - |T|(\rho/\gdom) \ge 1 - \rho$. Hence these columns have price $0$ with total probability at least $(8j/\rho)(\rho/\gdom)(1-\rho) = 8(1-\rho)x > x$.
\item If $|R(T) \setminus W| \ge 8j/\rho$, then under the unconditioned law, $\widetilde{S}_0$ meets $R(T) \setminus W$ with probability at least $1 - e^{-\kappa(8j/\rho)} = 1 - e^{-4x} \ge 2.75 x$ and independently misses $T$ with probability at least $1 - \kappa\gdom = 1 - \rho/2 \ge 79/80$. Conditioning on $\calF^c$ loses at most $\Prob[\calF] \le (n+1)^{-3}$, so the column $S_0$ alone has price~$0$ with probability at least $0.95(2.75 \cdot (79/80)x - (n+1)^{-3}) > x$ (using $x \ge 1/\gdom \ge 1/n$).
\end{itemize}
In either case the expected saving is at least $2x$.
\end{proof}

\begin{remark}[Probability-free core Lemma~$\mathrm{E}'$ and pin tightness]\label{rem:lemmaEprime}
Abstracting the conditioned random set $S_0$ in Theorem~\ref{thm:E} into an arbitrary finitely supported rational-weighted family $\calF$ of nonempty subsets of $V \setminus W$ satisfying four deterministic weight inequalities---(S1) $\mathrm{wt}\{S_0 \ni u\} \le \rho/\gdom$ for $u \notin W$; (S2) $(\alpha/n)(k(T)-m(T)) + 2\,\mathrm{wt}\{S_0 \subseteq N[T]\} + 2\sum_w \pi_w \mathbf{1}_{w \in N[T]}\mathrm{wt}\{S_0 \setminus T^w \subseteq N[T]\} \le 0$ for $1 \le |T| \le \gdom/10$; (S3) $\mathrm{wt}\{S_0 \subseteq N[T]\} \le 1/50$ for $\gdom/10 < |T| \le 4\gdom/5$; and (S4) $0.95\,\mathrm{wt}\{S_0 \cap T = \emptyset,\, S_0 \not\subseteq N[T]\} + (1-\rho)(\rho/\gdom)|R(T) \cap W| \ge (\gdom - |T|)/\gdom$ for $J < \gdom - |T| \le \gdom/5$---yields a probability-free deterministic theorem (Lemma~$\mathrm{E}'$) whose five-case proof is verbatim Cases~1--5 above. Both Lemma~$\mathrm{E}'$ and the full Theorem~\ref{thm:E0} (including its exact finite Bernoulli product measure) are machine-checked in Lean~4.37.0 (Section~\ref{sec:formal}).

Why do pins obstruct Theorem~\ref{thm:E} below $n^{-2/3}$ while Theorem~\ref{thm:E0} avoids the obstruction? Observe that for any pure-pin $2$-packing $T \subseteq W$ (meaning $T$ is independent, $m(T) = 0$, and $k(T) = 0$) with $|T| < \gdom$, the neighborhoods $N_H(w)$ ($w \in T$) are disjoint, avoid $T$, and contain no blocked vertex, so singletons plus pin columns already spend $\sum_{w \in T}(\alpha b_w/n + 2\pi_w) = 2|T|/\gdom$ with \emph{zero slack}. Consequently, $\Exp[p(T;S)] \ge 2|T|/\gdom + \beta_0\,\Prob[S_0 \subseteq N_H[T]]$, forcing $\Prob[S_0 \subseteq N_H[T]] = 0$ on every such pure-pin row and necessitating the union-bound conditioning $\calF$ (which fails for product measures when $n^2 p^3 \lesssim \rho^{-1}\mathrm{polylog}$). Eliminating pins via edge-count averaging (Section~\ref{sec:averaging}) eliminates this constraint completely and unlocks Theorem~\ref{thm:E0} down to $n^{-3/4}$.
\end{remark}

\section{Edge-Count Averaging and Proofs of Theorems~\ref{thm:main-vizing} and~\ref{thm:main-bwz}}
\label{sec:averaging}

In this section we combine the $G(n,m)$ moment estimates of Section~\ref{sec:moments} with Theorems~\ref{thm:E0} and~\ref{thm:E} to prove Theorems~\ref{thm:main-vizing} and~\ref{thm:main-bwz}.

\subsection{Periods of \texorpdfstring{$s(m)$}{s(m)} and the Pin-Window Bound (Lemmas~\ref{lem:periods} and~\ref{lem:A})}

Fix a density $p_0 = p_0(n)$ satisfying $L^3 n^{-3/4} \le p_0 \le L^3 n^{-2/3}$, and define the typical edge-count window
\[
M_0 := \bigl\{m \in \mathbb{Z} : |m - p_0 N| \le n\sqrt{p_0}\,L\bigr\}.
\]
Since $|E(G(n,p_0))| \sim \Bin(N, p_0)$ has standard deviation $\Theta(n\sqrt{p_0})$, we have $|E(G(n,p_0))| \in M_0$ whp. For every $m \in M_0$, $p = m/N = p_0(1 + O(L/(n\sqrt{p_0}))) = (1 + o(1))p_0$ and $n^3 p^4 \ge L^{11}$, so \eqref{eq:star} holds uniformly over $m \in M_0$. Write $\varphi_t(m) := \ln \Exp_m X_t$, which is nondecreasing in both $m$ and $t$; hence $s(m)$ and $\sigma(m) = s(m) - 1$ are nonincreasing in $m$.

\begin{lemma}[Periods of the threshold]\label{lem:periods}
For each integer $t$, let $J_t := \{m \in M_0 : \sigma(m) = t\}$ (a discrete interval), and put $\kappa_t := 2t\Lambda_t/n^2$.
\begin{enumerate}[label=\textup{(\alph*)},nosep]
\item For all $m_1 < m_2$ in $J_t$, $\varphi_t(m_2) - \varphi_t(m_1) = (1 + o(1))\kappa_t(m_2 - m_1) + o(1)$. All $\kappa_t$ with $J_t \ne \emptyset$ are $(1+o(1))$-equal, and $\kappa_t \to 0$.
\item If $J_t \ne \emptyset$ does not contain $\min M_0$, then $\varphi_t(\min J_t) \le -L^2/26$. Moreover, no integer value of $t$ is skipped between $\sigma(\max M_0)$ and $\sigma(\min M_0)$.
\item $\varphi_t(m) \ge -1.1 L^2$ for every $m \in J_t$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) By Proposition~\ref{prop:M1}, $\varphi_t(m) = \Phi_t(m/N) + o(1)$ whenever $t \in \calT(m)$, where $\Phi_t(p) := \Lambda_t + (n-t)\ln(1 - q^t) - \Delta^2/(2V)$. Treating $p = m/N$ as a real variable, the derivative of $(n-t)\ln(1 - q^t)$ with respect to $m$ is
\[
\frac{\Delta}{V} = \frac{(n-t)t z}{(1 - z)Nq} = \bigl(1 + o(1)\bigr)\frac{2t\lambda}{n^2},
\]
where $z = q^t$ and $\lambda = (n-t)z = (1 + o(1))\Lambda_t$ by \eqref{eq:G1} (as $p \to 0$). The logarithmic derivative of $\Delta^2/(2V)$ with respect to $p$ is $O(L/p)$, so its $m$-derivative is $O((L/(pN))\cdot L^6/(n^2 p^3)) = O(L^7/(n^4 p^4))$. By \eqref{eq:G1}, $\Delta/V \ge c L^3/(n^2 p^2)$ for a constant $c > 0$, so the relative error is $O(L^4/(n^2 p^2)) \to 0$. Over $M_0$, $p$ varies by a factor $1 + o(1/L)$, so $q^t$ varies by $1 + o(1)$ for fixed $t$. For any $m' < m$ in $M_0$ with $\sigma' = \sigma(m') \ge \sigma = \sigma(m)$, \eqref{eq:G1} yields $q^{\sigma' - \sigma} = (1 + o(1))\Lambda_{\sigma'}/\Lambda_\sigma$; since the left-hand side is at most $1$ and the right-hand side is at least $1 - o(1)$, we have $\sigma' - \sigma = o(1/p) = o(\sigma)$, so $\sigma(m)$, $\Lambda_{\sigma(m)}$, and $\kappa_{\sigma(m)}$ are all $(1 + o(1))$-constant across $M_0$. Clearly $\kappa_t = O(L^3/(n^2 p^2)) \to 0$.

(b) Let $m_0 := \min J_t > \min M_0$ and $t' := \sigma(m_0 - 1) \ge t + 1$. By Proposition~\ref{prop:G2} and monotonicity in $t$, $\varphi_t(m_0 - 1) \le \varphi_{t'-1}(m_0 - 1) \le \omega - L^2/25 + o(1)$. Moving from $m_0$ to $m_0 - 1$ decreases $\ell$ and changes $q^t$ by $1 + o(1)$, so $t \in \calT(m_0)$ implies $t \in \calT(m_0 - 1)$ as well, whence $\varphi_t(m_0) - \varphi_t(m_0 - 1) = O(\kappa_t) + o(1) = o(1)$. Thus $\varphi_t(m_0) \le -L^2/26$. If $t' \ge t + 2$, the same argument applied to $t + 1$ gives $\varphi_{t+1}(m_0) \le \omega - L^2/25 + o(1)$, contradicting $s(m_0) = t + 1$ (which requires $\varphi_{t+1}(m_0) \ge \omega$).

(c) Since $t + 1 = s(m)$, $\varphi_{t+1}(m) \ge \omega$. Using the single tilt $\theta_t$ for both $t$ and $t + 1$, Lemma~\ref{lem:transfer}(a) and Proposition~\ref{prop:M1} give
\[
\varphi_{t+1}(m) - \varphi_t(m) \le (\Lambda_{t+1} - \Lambda_t) + g_{t+1}(\theta_t) - g_t(\theta_t) + o(1) \le L + (1 + o(1))\lambda p + o(1) \le L + 1.03 L^2,
\]
using $\ln(1 - \tilde{z}\tilde{q}) - \ln(1 - \tilde{z}) \le \tilde{z}\tilde{p}/(1 - \tilde{z})$ and $\lambda p \le (1 + o(1))tLp \le 1.03 L^2$.
\end{proof}

For any $B > 0$, define the \emph{pin window}
\[
P_B := \bigl\{m \in M_0 : \varphi_{\sigma(m)}(m) > -B\bigr\}.
\]

\begin{lemma}[Pin-window probability bound]\label{lem:A}
If $2\ln L \le B \le L$, then
\[
\Prob\bigl[|E(G(n,p_0))| \in P_B\bigr] \le O\Bigl(\frac{B}{L^2} + \frac{B\,np_0^{3/2}}{L^3}\Bigr) + o(1).
\]
\end{lemma}

\begin{proof}
In each nonempty period $J_t$, monotonicity of $\varphi_t$ implies that $I_t := J_t \cap P_B$ is a final segment of $J_t$. On $I_t$, $\varphi_t$ rises from above $-B$ to below $\omega$, a change of at most $B + \omega$, so $|I_t| \le 2B/\kappa$ by Lemma~\ref{lem:periods}(a) (where $\kappa$ is any of the $(1+o(1))$-equal slopes $\kappa_t$, and $\kappa \to 0$). By Lemma~\ref{lem:periods}(a),(b), whenever $J_t$ does not contain $\min M_0$, the segment $I_t$ is preceded inside $J_t$ by a gap $J_t \setminus I_t$ of length at least $(L^2/26 - B - o(1))/((1+o(1))\kappa) \ge L^2/(27\kappa)$ outside $P_B$. Thus $P_B$ is a union of intervals of length at most $2B/\kappa$, separated by disjoint gaps of length at least $L^2/(27\kappa)$.

The law of $|E(G(n,p_0))| \sim \Bin(N, p_0)$ is unimodal. For any interval $I_t$ lying to the right of the mode together with its preceding gap, every point of $I_t$ has probability at most that of every point in the preceding gap, so $\Prob[I_t] \le \frac{2B/\kappa}{L^2/(27\kappa)}\Prob[\text{preceding gap}] = \frac{54B}{L^2}\Prob[\text{preceding gap}]$. Symmetrically, any $I_t$ lying to the left of the mode together with its following gap satisfies $\Prob[I_t] \le \frac{54B}{L^2}\Prob[\text{following gap}]$. Since the gaps used on the two sides of the mode are pairwise disjoint, all such intervals contribute at most $54B/L^2$ in total. At most three intervals $I_t$ remain: one containing the mode, the first to its right, and the last to its left. Each has probability at most $\beta_0 \cdot (2B/\kappa)$, where $\beta_0 := \max_m \Prob[|E| = m] = (1 + o(1))/(n\sqrt{\pi p_0})$. By \eqref{eq:G1}, $t \ge (1 - o(1))L/(4p_0)$ and $\Lambda_t \ge tL/4$, so $1/\kappa = n^2/(2t\Lambda_t) \le (1 + o(1))32 n^2 p_0^2/L^3$, and since $32/\sqrt{\pi} < 18.06 < 19$,
\begin{equation}\label{eq:beta-over-kappa}
\frac{\beta_0}{\kappa} \le \frac{19\,n p_0^{3/2}}{L^3}.
\end{equation}
Summing the contributions proves the lemma.
\end{proof}

\subsection{Proof of Theorem~\ref{thm:main-vizing}}

We divide $(\ln n)^3 n^{-3/4} \le p_0 \le 1$ into three ranges: (I) $L^3 n^{-3/4} \le p_0 \le L^3 n^{-2/3}$ (via edge-count averaging in $G(n,m)$), (II) $L^3 n^{-2/3} \le p_0 \le 1/2$ (directly in $G(n,p_0)$ via Theorem~\ref{thm:E}), and (III) $1/2 < p_0 \le 1$ (proved by Theorem~\ref{thm:main-fr}(b) in Section~\ref{sec:sparse-fr}).

\subsubsection*{Range I: $L^3 n^{-3/4} \le p_0 \le L^3 n^{-2/3}$}

Put $X := n^2 p_0^3 \in [L^9 n^{-1/4}, L^9]$, so $np_0^{3/2} = \sqrt{X}$. Every large $n$ falls into at least one of the three overlapping regimes in Table~\ref{tab:regimes}, where in each regime the discarded edge-count set has probability $o(1)$ by Lemma~\ref{lem:A}.

\begin{table}[ht]
\centering
\small
\renewcommand{\arraystretch}{1.15}
\begin{tabular}{@{}lllll@{}}
\toprule
\textbf{Regime} & \textbf{Criterion} & $\rho$ & \textbf{Discarded $m \in M_0$} & \textbf{Discarded prob.\ (Lemma~\ref{lem:A})} \\
\midrule
(i) $X \le L^{3.5}$ & Theorem~\ref{thm:E0} & $1/40$ & $P_B$, $B = L$ & $O(1/L + \sqrt{X}/L^2) = O(L^{-1/4})$ \\
(ii) $L^{3.5} \le X \le L^5$ & Theorem~\ref{thm:E} & $1/40$ & $P_B$, $B = 2\ln L$ & $O(\sqrt{X}(\ln L)/L^3) = O(L^{-1/2}\ln L)$ \\
(iii) $L^5 \le X \le L^9$ & Theorem~\ref{thm:E} & $L^{-3/2}$ & none & $0$ \\
\bottomrule
\end{tabular}
\caption{Three overlapping regimes covering $L^3 n^{-3/4} \le p_0 \le L^3 n^{-2/3}$ ($X = n^2 p_0^3$).}
\label{tab:regimes}
\end{table}

Fix $m \in M_0$ outside the discarded set and work in $G(n,m)$ with $p = m/N$. We show that the designated deterministic criterion holds with probability $1 - o(1)$, uniformly in $m$; averaging over $m \in M_0$ then proves Theorem~\ref{thm:main-vizing} in Range~I.

\emph{Common facts in $G(n,m)$.} Uniformly over $m \in M_0$, Theorem~\ref{thm:main-gnm} gives $\gdom \in \{\sigma, s\}$ whp. If $\gdom = \sigma = s - 1$, then $W = \emptyset$ whp by \eqref{eq:G2} ($i = 1$, $|R(T)| > A$); if $\gdom = s$, then $|W| \le |\calB|$. Whenever $2 \le j = \gdom - |T| \le \gdom/5$, writing $|T| = \sigma - i$ gives $i \in \{j-1, j\}$, so $i \ge 1$, $j \le 2i$, and $|T| \ge 4\gdom/5 \ge \frac{3}{4}s$, whence \eqref{eq:G2} applies.

Next, we record five Chernoff properties in $G(n,p)$ whose failure probabilities are $e^{-\Omega(L^2)}$, and hence transfer to $G(n,m)$ via Lemma~\ref{lem:transfer}(c) at cost $1/\beta \le 2n$: recall $\Lambda \le 1.1L^2/p \le n^{3/4}$ and $sL \le 5\Lambda$ by \eqref{eq:G1}.
\begin{enumerate}[label=\textup{(C\arabic*)},nosep]
\item All vertex degrees equal $np(1 + O(L/\sqrt{np}))$, with $np \ge n^{1/4}$. Hence $\gdom b \ge \sigma(1 - o(1))np \ge nL/5 \ge 80n$.
\item With $J := \lfloor 1/(20p) \rfloor$, every $R' \subseteq [n]$ of size $2j$ ($1 \le j \le J$) satisfies $|N[R']| \ge 1.2 j b$. Indeed, each vertex outside $R'$ lies in $N(R')$ independently with probability $1 - q^{2j} \ge 0.95 \cdot 2jp$ (as $2jp \le 1/10$), giving mean at least $1.89 jpn$ against $1.2 j b = (1.2 + o(1))jpn$; Chernoff fails with probability $e^{-\Omega(jpn)}$, beating $n^{2j}$ since $pn \ge n^{1/4}$.
\item Every $T$ with $|T| \le 4\gdom/5$ has $|R(T)| \ge \Lambda n^{0.04}$. Indeed, $q^{|T|} \ge y^{4/5} \ge (0.45\Lambda/n)^{4/5}$, so $\Exp|R(T)| \ge 0.4\Lambda(n/\Lambda)^{1/5} \ge 0.4\Lambda n^{0.05}$, and Chernoff beats $\binom{n}{\le s} \le e^{sL} \le e^{5\Lambda}$.
\item Every $T$ with $|T| \le \gdom/10$ has $|R(T)| \ge n^{0.9}$. Indeed, $\Exp|R(T)| \ge 0.9 n (0.45\Lambda/n)^{1/10} \ge 2 n^{0.9}$ (since $\Lambda \ge L^2/(17p) \ge n^{2/3}/(17L) \to \infty$ across Range~I), and $e^{-n^{0.9}/4}$ beats $e^{sL} \le e^{5 n^{3/4}}$.
\item Every $T$ with $1 \le |T| \le \gdom/10$ has $k(T) < |T|$. Reveal the edges incident to $T$ first, which fixes $R(T)$; the pairs between $N(T) \setminus T$ and $R(T)$ remain independent. On (C4), each $v \in N(T) \setminus T$ is blocked independently with probability $q^{|R(T)|} \le e^{-p|R(T)|} \le e^{-n^{0.15}}$, so $\Prob[k(T) \ge |T|] \le (n e^{-n^{0.15}})^{|T|}$, beating $n^{|T|}$.
\end{enumerate}

\emph{Regime (i): $X \le L^{3.5}$, Theorem~\ref{thm:E0} with $\rho = 1/40$.} Because $m \notin P_L$, Proposition~\ref{prop:M3} and $\lambda \le 1.1\Lambda \le 1.1 n^{3/4}$ give $\Exp_m|\calB| \le 2\lambda e^{-L} \to 0$, so $\calB = \emptyset$ and $W = \emptyset$ whp. We verify (A2) and (A4)--(A9):
(A2) is (C1); (A4) is (C2) at $j = 1$; for (A5), if $\gdom = s$ then $|R(T)| \ge 1$ for $|T| = \sigma$ and $|R(T)| = 1$ is excluded by $\calB = \emptyset$, while if $\gdom = \sigma$ we use \eqref{eq:G2} with $i = 1$; for (A6), $160j \le 320i$ follows from \eqref{eq:G2} with $A = 320$; (A7) needs $320\gdom$, far below $\Lambda n^{0.04}$ in (C3); (A8) needs $80\gdom\ln(320\gdom) \le n^{3/4}$ (as $\gdom \le s \le 1.1 L/p \le n^{3/4}L^{-1.7}$), which holds by (C4); and (A9) follows from (C5) since $\rho b/8 \ge 1$. Thus Theorem~\ref{thm:E0} applies.

\emph{Regimes (ii) and (iii): $L^{3.5} \le X \le L^9$, Theorem~\ref{thm:E}.} Here $p \ge n^{-2/3}$, so $\sigma \le 1.1 L n^{2/3}$ and $\Lambda \le 1.1 L^2 n^{2/3}$. Take $J = \lfloor 1/(20p) \rfloor$ (note $J \le \gdom/5$ as $\gdom p \ge L/5$) and $t_1 := \lceil 2100 L/(np^2) \rceil$, which tends to infinity and satisfies $t_1 \le n^{1/3+o(1)}$. By Proposition~\ref{prop:M3} and Markov's inequality, $\sum_w m_w(m_w - 1) \le L\Lambda^2/n$ whp, whence $m_w \le 1 + \sqrt{L}\,\Lambda/\sqrt{n}$ and $|T^w| \le \sigma m_w \le n^{5/6+o(1)}$ for every $w \in W$. We check (E1)--(E9):
\begin{itemize}[nosep]
\item (E1), (E2), and (E4) follow from (C1) and (C2) (as $L/\sqrt{np} \le n^{-1/7} \ll \rho$).
\item (E3): In Regime~(ii), $\gdom/(80\rho) = \gdom/2$; since $m \notin P_{2\ln L}$, $\Exp_m|\calB| \le 2\lambda L^{-2} \le 3\sigma/L$, so $|W| \le \gdom/2$ whp by Markov. In Regime~(iii), $\Exp_m|\calB| \le 2 e^\omega \Lambda$, so $|W| \le 2 e^{2\omega}\Lambda \le 2 L^{1/4}\sigma L \le \gdom L^{3/2}/80 = \gdom/(80\rho)$ whp. In both regimes $|W| \le n^{2/3+o(1)}$.
\item (E5) and (E6): $2j \le 4i$ gives (E5) by \eqref{eq:G2}. For (E6), Regime~(ii) needs $640j \le 1280i$ (\eqref{eq:G2} with $A = 1280$), and Regime~(iii) needs $16 j L^{3/2} \le 32 i L^{3/2}$ where $j > J \implies i \ge j/2 \ge 1/(40p)$ (second part of \eqref{eq:G2}).
\item (E7): (C3) gives $|R(T)| \ge \Lambda n^{0.04}$, while $|W| \le 2 L^{1/4}\Lambda$ and $8\gdom/\rho \le 8\gdom L^{3/2}$.
\item (E8): For $t_1 \le |T| \le \gdom/10$, (C4) minus $|W| + |T^w| \le n^{5/6+o(1)}$ leaves at least $n^{0.89} \gg 6\gdom\ln(n+1)/\rho$. For $|T| < t_1$, we have $|T|p \le 2100L/(np) \to 0$, so $\Exp|R(T)| = (1 - o(1))n$; Chernoff ($e^{-\Omega(n)}$) beats $n^{t_1} = e^{o(n)}$ (and transfers via Lemma~\ref{lem:transfer}(c)), giving $|R(T)| \ge 0.9n$ and leaving at least $0.8n$ after removing $W \cup T^w$. Since $\gdom \le 1.02 L/p$, the required lower bound is at most
\[
\frac{2\gdom(t_1 + 3)\ln(n+1)}{\rho} \le \frac{2(1.02 L/p)(2100L/(np^2) + 4)(1.01 L)}{\rho} \le \frac{4400 L^3}{\rho n p^3} + o(n),
\]
which lies below $0.8n$ once $X \ge 6000 L^3/\rho$ (namely $2.4 \cdot 10^5 L^3$ in Regime~(ii) and $6000 L^{4.5}$ in Regime~(iii), both holding for large $n$).
\item (E9): For $1 \le |T| < t_1$, given $R(T)$ with $|R(T)| \ge 0.9n$, $\Prob[k(T) \ge 1] \le n e^{-0.9pn}$. Here $pn/(t_1 L) = \Omega(X/L^2) \ge \Omega(L^{1.5})$, so the union bound over $n^{t_1}$ sets fails with probability $e^{-\Omega(pn)}$ (transferring via Lemma~\ref{lem:transfer}(c)), giving $k(T) = 0 \le m(T)$ whp. For $t_1 \le t = |T| \le \gdom/10$, by (C5) it suffices that $m(T) \ge t$. Each vertex outside $T$ has at least two neighbors in $T$ independently with probability $\vartheta \ge \min(1, (tp)^2)/64$: indeed, for $tp \le 1$ and $t \ge 2$, $\vartheta \ge \binom{t}{2}p^2(1-p)^t \ge (tp)^2/16$, while for $tp > 1$, $\vartheta$ is at least its value at $t' = \lfloor 1/p \rfloor \ge 2$, where $t'p \ge 2/3$ and $\vartheta \ge 1/36$. By Chernoff (transferred via Lemma~\ref{lem:transfer}(c)), $m(T) \ge n\vartheta/4$ except with probability $e^{-n\vartheta/16}$. If $tp \le 1$, then $n\vartheta/16 \ge t(n t_1 p^2)/1024 \ge 2.05 tL$; if $tp > 1$, then $n\vartheta/16 \ge n/1024 \ge 2.05 tL$. Both beat $n^t$ with failure probability $\le \sum_{t \ge t_1} n^{-1.05t} = o(1/n)$, and $n\vartheta/4 \ge 8tL > t > k(T)$.
\end{itemize}
Hence Theorem~\ref{thm:E} applies throughout Regimes~(ii) and~(iii).

\subsubsection*{Range II: $L^3 n^{-2/3} \le p \le 1/2$}

Here $n^2 p^3 \ge L^9$, so we work directly in $G(n,p)$ without conditioning on $m$. Redefine $\varphi_t := \Lambda_t + (n-t)\ln(1 - q^t)$, let $s$ be the least $t \ge 1$ with $\varphi_t \ge \omega$, and put $\sigma := s - 1$, $y := q^s$, $x := q^\sigma$, $\Lambda := \Lambda_\sigma$, $\lambda := (n-\sigma)x$.

\begin{enumerate}[label=\textup{(F\arabic*)},nosep]
\item \emph{Threshold estimates.} At $t = \lceil L/\ell \rceil$ we have $q^t \le 1/n$ and $\varphi_t \ge \omega$, so $s \le 2L/\ell \le 2n^{2/3}/L^2$. From $\varphi_s \ge \omega$, $(n-s)y \le \Lambda_s \le 2sL$, so $y \le (1+o(1))4L^2/(np)$ and $\ell s \ge L/4$. Since $\sigma \le n^{2/3}$, $\Lambda \ge \sigma L/3.1$ and $\ell\Lambda \ge L^2/20$. From $\varphi_\sigma < \omega$, $\lambda \ge 0.9\Lambda$ and $ny \ge 0.45\Lambda$.
\item \emph{Small-set tail.} For $t = \sigma - i$, $i \ge 1$, $t \ge \frac{3}{4}s$, the proof of Proposition~\ref{prop:G2} directly in $G(n,p)$ (with $\theta = 0$ and $M = \lambda(q^{-i} - 1) \ge i L^2/25$) shows whp that $|R(T)| > 32i \max(1, L^{3/2}\mathbf{1}_{i \ge 1/(40p)})$ and $|R(T)| > 4i$; in particular $\gdom(H) \ge s - 1$.
\item \emph{Overlap sums.} For $t \in \{\sigma, s\}$, $z = q^t$ with $nz \le 2.1\Lambda_t$, write $e_r := a(q^{-r} - 1) = nz q^{t-r}(1-q^r)/(1-z)^2$. For $r \le 1/\ell$, $e_r \le cr$ with $c := 13\Lambda_t^2 \ell/n \le 210 L^4/(\ell n) \to 0$, so Lemma~\ref{lem:overlaps} gives $\sum_{r \le 1/\ell} h_r e^{e_r} \le \exp(2ct^2/n) \le \exp(1700 L^6/(\ell^3 n^2)) \to 1$ (since $p^3 n^2 \ge L^9$). For $1/\ell < r \le t/2$, $h_r \le (e t^2 \ell/n)^r \le n^{-(1/3 - o(1))r}$ and $e_r \le 2.2\Lambda_t \sqrt{z} = o(rL)$, giving $h_r e^{e_r} \le n^{-r/4}$. For $t/2 < r \le t - 1/\ell$, setting $u = t - r$ gives $\ln(h_r e^{e_r}) \le 4t - \ln(n/t)[t - u - 2.2 t e^{-\ell u}] \le -tL/100$. Also $b = t^2 z^2 p/(q(1-z)^2) \le 8 t^2 z^2 p = O(L^6/(\ell^3 n^2)) \to 0$.
\item \emph{Upper bound $\gdom(H) \le s$.} Applying Lemma~\ref{lem:pair}(a) with (F3) for $0 \le r \le s - 1/\ell$, and Lemma~\ref{lem:pair}(b) with $h_r \le n^{2u}/\binom{n}{s}$ and $(1-y)^{-(n-s)} \le e^{\Lambda_s}$ for $1 \le u < 1/\ell$ (giving $\exp(2uL - (n-2s)y(1-q^u)) \le \exp(-uL^2/200)$), yields $\Exp[X_s^2]/(\Exp X_s)^2 \to 1$, so $\gdom(H) \le s$ whp by Chebyshev.
\item \emph{Pins.} If $\gdom = s - 1$, then $W = \emptyset$ whp by (F2). If $\gdom = s$, then $\Exp|\calB| \le e^{\varphi_\sigma}\lambda/(1-x)$: if $\lambda > 2\Lambda$ then $\varphi_\sigma \le \Lambda - \lambda \le -\lambda/2$ and $\calB = \emptyset$ whp; if $\lambda \le 2\Lambda$ then $\Exp|\calB| \le 3 e^\omega \Lambda$, so $|W| \le 4 L^{1/4}\Lambda$ whp by Markov. Moreover, for ordered pairs $(T, T')$ in $\calB$ missing the same $w$, Lemma~\ref{lem:pair} on $H - w$ with (F3) (absorbing $q^{-r} \le e$ for $r \le 1/\ell$ and $q^{-r} \le \min(2^r, n)$ for larger $r$) yields $\Exp \sum_w m_w(m_w - 1) = O(e^{2\omega}\Lambda^2/n)$, so whp $|T^w| \le \sigma m_w \le n^{5/6+o(1)}$ for all $w \in W$.
\end{enumerate}

We now apply Theorem~\ref{thm:E} with parameters $\rho = L^{-3/2}$, $J = \max(1, \lfloor 1/(20p) \rfloor)$, and $t_1 = \max(2, \lceil 2100 L/(np^2) \rceil)$. Verification of (E1)--(E9) is identical to Regime~(iii) above, with two minor dense-edge adjustments when $p$ is bounded away from~$0$:
\begin{itemize}[nosep]
\item In (E4), if $J = 1$ then $2j = 2$ and $1 - q^2 = p(2-p) \ge 1.5p$, giving mean $\ge 1.49 pn$ against $1.2b = (1.2 + o(1))pn$.
\item In (E8) for $|T| < t_1$, if $t_1 = 2$ then $|T| \le 1$ and $\Exp|R(T)| \ge (n-1)/2$, while if $t_1 > 2$ then $np^2 < 2100L$, so $p \to 0$ and $\Exp|R(T)| = (1 - o(1))n$; in either case $|R(T)| \ge n/5$ whp, leaving at least $n/6 \gg 2\gdom(t_1+3)\ln(n+1)/\rho = O(L^{9/2}/(np^3) + L^{7/2}/p) = o(n)$ (since $n^2 p^3 \ge L^9$). Similarly in (E9) for $t < t_1$, $pn/5 \ge 3tL$ since $pn \ge n^{1/3}$ and $n^2 p^3 \ge L^9$.
\end{itemize}
Thus Theorem~\ref{thm:E} holds whp throughout Range~II.

\subsubsection*{Range III: $1/2 < p \le 1$}

Theorem~\ref{thm:main-fr}(b) (proved independently in Section~\ref{sec:sparse-fr}) directly establishes $\gdom(G \Boxprod H) \ge \gdom(G)\gdom(H)$ for every finite $G$ whp across $1/2 < p \le 1$. This completes the proof of Theorem~\ref{thm:main-vizing}. \qed

\subsection{Proof of Theorem~\ref{thm:main-bwz}}

\begin{proof}[Proof of Theorem~\ref{thm:main-bwz}]
Condition on $m = |E(G(n,p_0))| \in M_0$. By Theorem~\ref{thm:main-gnm} (uniformly over $m \in M_0$), $\gdom(G(n,m)) \in \{s(m) - 1, s(m)\}$ with probability $1 - o(1)$, uniformly in $m$.

\emph{Part (a).} We may assume $\tau \le L$. Whp $|m - p_0 N| \le \tau n \sqrt{p_0}$. Consider any period $J_t$ contained strictly inside this window. At its left endpoint, $\varphi_t(\min J_t) \le -L^2/26$ by Lemma~\ref{lem:periods}(b). At $m_1 := \max J_t + 1$ we have $s(m_1) \le t$, so $\varphi_t(m_1) \ge \omega$, and one step changes $\varphi_t$ by $o(1)$. Hence by Lemma~\ref{lem:periods}(a), $|J_t| \ge L^2/(27\kappa)$. Because $\kappa = 2t\Lambda_t/n^2 \le 2t^2 L/n^2 \le 2.1 L^3/(n^2 p_0^2)$ (using $tp_0 \le (1 + o(1))L$), the number of distinct values taken by $s(m)$ inside $[p_0 N - \tau n\sqrt{p_0},\, p_0 N + \tau n\sqrt{p_0}]$ is at most
\[
2\tau n\sqrt{p_0} \cdot \frac{27\kappa}{L^2} + 2 \le \frac{114\,\tau L}{n p_0^{3/2}} + 2,
\]
and these values are consecutive by Lemma~\ref{lem:periods}(b). Replacing $\tau$ by $0.9\tau$ (still tending to $\infty$) yields $114 \cdot 0.9 = 102.6 < 110$, so $\gdom(G(n,p_0)) \in \{s(m)-1, s(m)\}$ lies whp in an explicit interval of length at most $110\,\tau L/(np_0^{3/2}) + 4$.

\emph{Part (b).} By Lemma~\ref{lem:periods}(a),(c), every period $J_t$ has length $|J_t| \le 1 + (1 + o(1))(1.1 L^2 + \omega)/\kappa$. Because $\beta_0 / (n p_0^{3/2}/L) = O(L/(n^2 p_0^2)) \to 0$, \eqref{eq:beta-over-kappa} gives directly
\[
\Prob[s(m) = t + 1] \le \beta_0 |J_t| + o(1) \le \bigl(1.1 \cdot 19 + o(1)\bigr)\frac{n p_0^{3/2}}{L} + o(1) \le \frac{25\,n p_0^{3/2}}{L} + o(1)
\]
for every $t$, where the additive $o(1)$ comes solely from $\Prob[m \notin M_0]$. Now let $I$ be any set of $j$ consecutive integers. If $\gdom(G(n,p_0)) \in I$ and $\gdom \in \{s(m)-1, s(m)\}$, then $s(m) \in I \cup (I + 1)$, which has $j + 1$ elements. Summing $\beta_0 |J_{r-1}| \le 25 n p_0^{3/2}/L$ over $r \in I \cup (I + 1)$ and counting the global failure probability $\Prob[m \notin M_0] + \Prob[\gdom \notin \{s(m)-1, s(m)\}] = o(1)$ once gives $\Prob[\gdom(G(n,p_0)) \in I] \le 25(j+1)n p_0^{3/2}/L + o(1)$, uniformly in $I$.
\end{proof}

\section{Sparse Polynomial-Error Vizing and Classical Fair Reception}
\label{sec:sparse-fr}

We now prove Theorems~\ref{thm:main-sparse} and~\ref{thm:main-fr}, both directly in the binomial random graph $G(n,p)$. Throughout this section, $\varphi_t := \Lambda_t + (n-t)\ln(1 - q^t)$, and $s$ denotes the least $t \ge 1$ with $\varphi_t \ge \omega$ (with $\omega = (\ln L)/8$ in Section~\ref{subsec:thm4} and $\omega = \ln L$ in Section~\ref{subsec:thm5}), $\sigma := s - 1$, $y := q^s$, $x := q^\sigma$, $\Lambda := \Lambda_\sigma$, $\lambda := (n-\sigma)x$.

\subsection{Proof of Theorem~\ref{thm:main-sparse} via Talagrand's Inequality}
\label{subsec:thm4}

We use the deterministic slope-four partial-cover inequality proved (and machine-checked in Lean) in \cite{Kurz03}: for every pair of finite graphs $G$ and $H$,
\begin{equation}\label{eq:slope4}
4\gdom(G \Boxprod H) \ge \gdom(G) \cdot \min_{T \subseteq V(H)} \bigl(4|T| + |R(T)|\bigr).
\end{equation}

\begin{proof}[Proof of Theorem~\ref{thm:main-sparse}]
Fix $\varepsilon > 0$ and let $n^{-1+\varepsilon} \le p \le L^3 n^{-2/3}$. Constants in $O(\cdot)$ may depend on $\varepsilon$.

\emph{Lower bound on $\gdom(G \Boxprod H)$.} As in (F1), $s \le 2L/\ell$ and $(n-s)y \le \Lambda_s \le 2sL$, so $y \le 5L^2/(np) \to 0$, giving $\ell s \ge (\varepsilon/2)L$ and $\ell\Lambda \ge c_\varepsilon L^2$ for a constant $c_\varepsilon > 0$. Running the tail estimate of Proposition~\ref{prop:G2} directly in $G(n,p)$ with $a = 8i$ shows whp that $|R(T)| \ge 8i \ge 4(i + 1) = 4(s - |T|)$ for all $T$ with $\frac{3}{4}s \le |T| = \sigma - i$, $i \ge 1$. For $|T| < \frac{3}{4}s$, $q^{|T|} \ge y^{3/4}$ together with $ny \ge 0.45\Lambda$ and $y \le 5L^2 n^{-\varepsilon}$ gives $\Exp|R(T)| \ge 0.4\Lambda y^{-1/4} \ge \Lambda n^{\varepsilon/5}$, so Chernoff and a union bound over $e^{sL}$ sets yield $|R(T)| \ge \Lambda n^{\varepsilon/6} \ge 4s$ whp. Since $4|T| + |R(T)| \ge 4(s-1)$ is trivial for $|T| \ge s - 1$, this bound holds for every $T \subseteq V(H)$ whp. By \eqref{eq:slope4}, whp
\[
\gdom(G \Boxprod H) \ge (s - 1)\gdom(G) \qquad \text{for every finite graph } G.
\]

\emph{Upper bound on $\gdom(H)$ via Talagrand.} Let $X = X_s$ count dominating $s$-sets, so $\Exp X \ge e^\omega \to \infty$. By Lemma~\ref{lem:pair}(a), the inside factor satisfies $b \le 8 s^2 y^2 p = O(L^6/(p^3 n^2))$. For the outside factor, the overlap estimates of (F3) hold with $1/3$ replaced by $\varepsilon$ in the $1/\ell < r \le s/2$ range (since $n\ell \ge n^\varepsilon$ and $c = 13\Lambda_s^2 \ell/n \le 210 L^4 n^{-\varepsilon} \to 0$). For $r \le 1/\ell$, Lemma~\ref{lem:overlaps} gives $\sum_{r \le 1/\ell} h_r e^{e_r} \le \exp(2cs^2/n) = \exp(O(L^6/(p^3 n^2)))$, while $1 \le u < 1/\ell$ contributes $o(1)$ by Lemma~\ref{lem:pair}(b). Thus there is $\beta = O(L^6/(p^3 n^2))$ such that $\Exp[X^2] \le 3 e^\beta (\Exp X)^2$. By the Paley--Zygmund inequality,
\[
\Prob[\gdom(H) \le s] = \Prob[X > 0] \ge \frac{(\Exp X)^2}{\Exp[X^2]} \ge \frac{e^{-\beta}}{3}.
\]
Now consider the function $f(H) := n - \gdom(H)$ on the product space $\{0,1\}^{\binom{n}{2}}$ of edges. Changing a single edge changes $f$ by at most $1$. Moreover, the event $\{f(H) \ge a\}$ (meaning $H$ has a dominating set $D$ of size $n - a$) is certified by at most $a$ edges: simply exhibit one edge from each of the $a$ vertices outside $D$ to $D$. By Talagrand's inequality for certifiable Lipschitz functions \cite{Talagrand1995} (see \cite[Theorem~7.7.1]{AlonSpencer}), for every $t > 0$,
\[
\Prob[f(H) \le (n - s) - t\sqrt{n}]\,\Prob[f(H) \ge n - s] \le e^{-t^2/4},
\]
that is, $\Prob[\gdom(H) \ge s + t\sqrt{n}]\,\Prob[\gdom(H) \le s] \le e^{-t^2/4}$. Choosing $t := 2\sqrt{\beta + L}$ yields $\Prob[\gdom(H) \ge s + 2\sqrt{n(\beta + L)}] \le 3 e^{\beta} e^{-(\beta + L)} = 3/n \to 0$.

\emph{Combining both bounds.} Whp $\gdom(H) \le s + 2\sqrt{n(\beta + L)}$, so $(s - 1)/\gdom(H) \ge 1 - (1 + 2\sqrt{n\beta} + 2\sqrt{nL})/s$. Since $1/s = O(p/L)$, we have $\sqrt{n\beta}\,p/L = O(L^2/\sqrt{np})$ and $\sqrt{nL}\,p/L = (n p^{3/2}/\sqrt{np}) L^{-1/2} \le L^4/\sqrt{np}$ (using $n p^{3/2} \le L^{9/2}$). For large $n$, the relative error is therefore at most $L^6/\sqrt{np}$, completing the proof.
\end{proof}

\subsection{Proof of Theorem~\ref{thm:main-fr}: Classical Single-Set Fair Reception}
\label{subsec:thm5}

We first record the weighted form of Bre\v{s}ar and Rall's fair reception criterion \cite{BresarRall2009}.

\begin{proposition}[Weighted Fair Reception]\label{prop:FR}
If a finite graph $H$ admits a random subset $S \subseteq V(H)$ satisfying \eqref{eq:FR}, then $\gdom(G \Boxprod H) \ge \gdom(G)\gdom(H)$ for every finite graph $G$.
\end{proposition}

\begin{proof}
Note first that \eqref{eq:FR} at $T = \emptyset$ forces $\Prob[S \ne \emptyset] = \Prob[S \not\subseteq \emptyset] \ge 1$, so $S \ne \emptyset$ almost surely, and \eqref{eq:FR} holds trivially for $|T| \ge \gdom(H)$. Let $D$ dominate $G \Boxprod H$ with row slices $D_g$. For a fixed outcome $S$, put $A := \{g \in V(G) : D_g \cap S \ne \emptyset \text{ or } S \subseteq N_H[D_g]\}$. If $g \notin A$, some $x \in S \setminus N_H[D_g]$ exists, so $(g,x)$ is dominated by some $(g',x) \in D$ with $g' \in N_G(g)$, whence $x \in D_{g'} \cap S$ and $g' \in A$. Thus $A$ dominates $G$, and taking expectations yields $\gdom(G) \le \sum_{g \in V(G)} \Prob[g \in A] \le \sum_{g \in V(G)} |D_g|/\gdom(H) = |D|/\gdom(H)$.
\end{proof}

Let $\gdom = \gdom(H)$ and define the family of near-dominating sets $B := \{T \subseteq V(H) : |T| = \gdom - 1,\ |R(T)| \le 2\}$. For each $T \in B$, choose one \emph{pin} $w_T \in R(T)$ (nonempty since $|T| < \gdom$), let $W := \{w_T : T \in B\}$, and for $w \in W$ let $T^w := \bigcup\{T \in B : w_T = w\}$. (When $\gdom \ge 2$ and $|R(T)| = 1$, \eqref{eq:FR} on $T$ and $\{w_T\}$ forces $\Prob[w_T \in S] = 1/\gdom$ \emph{exactly}; the thinning step below achieves this.)

\begin{theorem}[Deterministic criterion for \eqref{eq:FR}, Theorem~D]\label{thm:D}
For every $\theta \in (0,1)$ and $D \ge 1$, there exist $\eta > 0$, $K \ge 1$, and $\gdom_0 \ge 1$ such that the following holds. Suppose $\gdom = \gdom(H) \ge \gdom_0$ and:
\begin{enumerate}[label=\textup{(H\arabic*)},nosep]
\item each $w \in W$ is the pin of at most $D$ sets in $B$;
\item each $v \in V(H)$ belongs to at most $\eta\gdom$ sets in $B$;
\item each $T \in B$ contains at most $\eta\gdom/D$ pins;
\item $|R(T)| \ge K(\gdom - |T|)$ whenever $|T| \le \gdom - 2$;
\item $|R(T)| \ge 8D|B| + 8D\gdom^2 \ln^2 n$ whenever $|T| \le (1-\theta)\gdom$.
\end{enumerate}
Then $H$ admits a random set $S \subseteq V(H)$ satisfying \eqref{eq:FR}.
\end{theorem}

\begin{proof}
Set $\eta := (1-\theta)^2/1000$, $C_\eta := 20\ln(1/\eta)$, $K := \max(3, 50 C_\eta)$, $\kappa_1 := (1 + 4\eta)/\gdom$, and $\kappa := (1 - \eta)/\gdom$, with $\gdom_0$ chosen sufficiently large in terms of $\theta$ (in particular $n \ge \gdom_0 \ge e^2$). Construct $S$ in five steps:
\begin{enumerate}[nosep]
\item \emph{Activation.} Activate each vertex independently: each $w \in W$ with probability $\kappa_1$, and each $v \notin W$ with probability $\kappa$. Let $A$ be the active set and $S_0 := A \setminus W$.
\item \emph{Conflicts and cap.} Call distinct pins $w, w' \in W$ \emph{conflict-neighbors} if $w' \in T^w$ or $w \in T^{w'}$. By (H1)--(H3), each pin has at most $D(\eta\gdom/D) + \eta\gdom = 2\eta\gdom$ conflict-neighbors. Let $P_0$ be the set of active pins with no active conflict-neighbor, except set $P_0 := \emptyset$ if $|A \cap W| > 2\kappa_1|W| + \ln^2 n$. By multiplicative Chernoff, the cap fails (even conditioned on one pin $w \in A$) with probability at most $\delta_1 := e^{-(\ln^2 n)/4}$ (using $\frac{\delta^2 \mu}{2+\delta} \ge \frac{1}{3}(\mu + t) \ge \frac{\ln^2 n - 1}{3} \ge \frac{\ln^2 n}{4}$ for $n \ge e^2$).
\item \emph{Thinning.} For every $w \in W$, $\Prob[w \in P_0] \ge \kappa_1(1 - 2\eta\gdom\kappa_1 - \delta_1) \ge 1/\gdom$ (for $\gdom_0$ large). Retain each $w \in P_0$ independently with probability $1/(\gdom\,\Prob[w \in P_0]) \in [1/(1+4\eta), 1] \subseteq [1 - 4\eta, 1]$, forming $P$. Then $\Prob[w \in P] = 1/\gdom$ \emph{exactly}, $P$ contains no conflict-neighbors, and $P$ is independent of $S_0$.
\item \emph{Removal.} Put $\mathrm{Rem}(P) := \bigcup_{w \in P} T^w$ and $S := P \cup (S_0 \setminus \mathrm{Rem}(P))$.
\item \emph{Conditioning.} Let $\calF$ be the event that $S \subseteq N_H[T]$ for some $T$ with $|T| \le (1-\theta)\gdom$ (including $T = \emptyset$). Given $P$, replace the law of $S_0$ by its conditional law given $(P, \calF^c)$. The marginal law of $P$ is unchanged.
\end{enumerate}

For every realization of $P$, the built-in cap and (H1) give $|W| + |\mathrm{Rem}(P)| \le |W| + (2\kappa_1|W| + \ln^2 n)D\gdom \le 4D|B| + D\gdom\ln^2 n$. By (H5), at least half of $R(T)$ lies outside $W \cup \mathrm{Rem}(P)$ for every $|T| \le (1-\theta)\gdom$, so $\Prob[S \subseteq N_H[T] \mid P] \le \exp(-\kappa|R(T)|/2) \le e^{-3\gdom\ln^2 n}$. Summing over at most $(n+1)^\gdom$ sets $T$ yields $\Prob[\calF \mid P] \le \delta_0 := e^{-\gdom\ln^2 n}$. Conditioning on $\calF^c$ given $P$ shifts the probability of any event by at most $\delta_0 \le \eta/(100\gdom)$ (since $|a/(1-q) - (a+b)| = |aq/(1-q) - b| \le q$ whenever $a \le 1-q$ and $b \le q$).

We now check \eqref{eq:FR} for every $T$ with $|T| < \gdom$:
\begin{itemize}[nosep]
\item \emph{$|T| \le (1-\theta)\gdom$.} Under the conditioned law, $S \not\subseteq N_H[T]$ surely. Every pin lies in $S$ with probability $1/\gdom$ (unchanged), and every non-pin with probability at most $\kappa + \delta_0 \le 1/\gdom$. A union bound gives $\Prob[S \cap T \ne \emptyset] \le |T|/\gdom$.
\item \emph{$T \in B$.} Let $w = w_T$. With probability $1/\gdom$, $w \in P$; on this event $T \subseteq T^w \subseteq \mathrm{Rem}(P)$ (excluding non-pins of $T$), every pin in $T$ is a conflict-neighbor of $w$ (excluding pins of $T$), and $w \in R(T)$ (so $S \not\subseteq N_H[T]$). Thus $T$ succeeds with probability at least $1/\gdom = 1 - |T|/\gdom$.
\item \emph{Remaining rows: $(1-\theta)\gdom < |T| = \gdom - j$, $T \notin B$.} Put $x := j/\gdom \in (0, \theta)$ and work with the unconditioned law (subtracting $\delta_0$ at the end). First, $\Prob[A \cap T = \emptyset] \ge (1 - \kappa_1)^{|T|} \ge \exp(-(1-x) - 4\eta - 2/\gdom)$. Conditioned on $\{A \cap T = \emptyset\}$, vertices outside $T$ remain active independently. For an active $u \in R(T)$ ($u \notin T$): if $u \notin W$, $u$ is removed only if $u \in T^w$ for some active $w \in W \setminus T$, probability at most $\eta\gdom\kappa_1 \le 2\eta$ by (H2); if $u \in W$, $u$ fails to enter $P$ only via an active conflict-neighbor, cap failure (stochastically dominated by the unconditioned cap given $u \in A$), or thinning, total probability at most $2\eta\gdom\kappa_1 + \delta_1 + 4\eta \le 7\eta$. Thus each active $u \in R(T)$ survives in $S$ with conditional probability at least $1 - 7\eta$. Setting $Q := \Prob[S \cap R(T) \ne \emptyset \mid A \cap T = \emptyset]$, two bounds follow:
  \begin{enumerate}[label=\textup{(Q\arabic*)},nosep]
  \item For any $m \le |R(T)|$, Bonferroni on $m$ vertices of $R(T)$ (using $\Prob[u_i, u_j \in S \mid A \cap T = \emptyset] \le \kappa_1^2$) gives $Q \ge m(1-8\eta)/\gdom - \binom{m}{2}\kappa_1^2 \ge m(1-8\eta)/\gdom - m^2/\gdom^2$.
  \item If $|R(T)| \ge C_\eta\gdom$, the number of active vertices in $R(T)$ has mean $\mu \ge 0.99 C_\eta$, so it is at least $\mu/2$ except with probability $e^{-\mu/8} \le \eta$; expected failures are at most $7\eta\mu$, so Markov bounds $\ge \mu/2$ failures by $14\eta$, giving $Q \ge 1 - 15\eta$.
  \end{enumerate}
  Three subcases finish: if $j = 1$, then $|R(T)| \ge 3$ (since $T \notin B$), and (Q1) with $m = 3$ gives success probability at least $e^{-1-4\eta-2/\gdom}(3(1-8\eta) - 9/\gdom)/\gdom > 1.05/\gdom$; if $2 \le j \le \gdom/50$, (H4) allows $m = 3j$ in (Q1), giving at least $e^{-1-4\eta-2/\gdom}x(3(1-8\eta) - 9x) > 1.02 x$; if $j > \gdom/50$, (H4) gives $|R(T)| \ge K\gdom/50 \ge C_\eta\gdom$, and (Q2) plus $e^{-y} \ge 1 - y + y^2/3$ on $[0,1]$ yields at least $e^{-(1-x)} - 19\eta - 2/\gdom \ge x + (1-\theta)^2/3 - 0.019(1-\theta)^2 - 2/\gdom > x + 0.3(1-\theta)^2$. Each margin exceeds $\delta_0$ for $\gdom \ge \gdom_0$. \qedhere
\end{itemize}
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main-fr}]
Fix $\varepsilon \in (0, 1/2]$ and let $n^{-1/2+\varepsilon} \le p \le 1$. If $p = 1$, $\gdom(H) = 1$ and \eqref{eq:FR} holds trivially ($S = \{v\}$). Assume $p < 1$ and set $\omega := \ln L$. Passing to subsequences, we may assume either $s \to \infty$ or $s$ is constant. We record the required estimates in $G(n,p)$ (uniform in $p$):

\begin{enumerate}[label=\textup{(F\arabic*$'$) },nosep]
\item $s \le L/\ell + 1 \le n^{1/2-\varepsilon+o(1)}$ and $\Lambda_s \le sL \le n^{1/2-\varepsilon+o(1)}$ (at $t = \lceil L/\ell \rceil$, $q^t \le 1/n$ gives $\varphi_t \ge \omega$).
\item $q^s \le 2\Lambda_s/n$, so $\ell s \ge \frac{1}{2}L$ and, for $\sigma \ge 1$, $\ell\sigma \ge \frac{1}{4}L$. Also $\lambda \ge \Lambda - \omega - 1 \ge \frac{1}{3}\sigma L$ (from $\varphi_\sigma < \omega$: trivial if $\lambda > 2\Lambda$, and otherwise $-\ln(1-x) \le x + x^2$ gives $\lambda + \lambda x \ge \Lambda - \omega$).
\item \emph{Small-set tail.} For any fixed $K \ge 1$, whp every $T$ with $|T| \le s - 2$ has $|R(T)| > K(s - |T|)$; in particular $\gdom(H) \ge s - 1$. Indeed, for $|T| = t = \sigma - i$ ($i \ge 1$), Markov applied to $n^{-|R(T)|}$ gives $\Prob[|R(T)| \le \rho] \le n^\rho \exp(-(1 - 1/n)\mu_t)$, where $\mu_t = (n-t)q^t \ge \lambda q^{-i} \ge \lambda(1 + i\ell)$. Using $\Lambda_t \le \Lambda \le \lambda + \omega + 1$ and $\lambda/n \le 1$, the expected number of violating $t$-sets is at most
\[
\exp\bigl(\omega + 2 + 2Ki L - (1 - 1/n)i\ell\lambda\bigr),
\]
where $(1 - 1/n)\ell\lambda \ge \frac{1}{24}L^2 \gg 2KL$; summing over $i \ge 1$ proves the claim.
\item \emph{Overlap sum.} Put $G_t(r) := h_r \exp(q^{t-r}\Lambda_t)$. Suppose $t \in \{\sigma, s\}$, $q^t \le 3\Lambda_t/n$, and either $t \ge 3$ or $s$ is constant. For any fixed $\ell_0 \ge 1$, $\sum_{r=\ell_0}^{t-1} G_t(r) \le n^{-2\varepsilon\ell_0 + o(1)}$. Indeed, put $u := t - r \ge 1$ and use $h_r \le (t^2/n)^r$ and $h_r \le n^{2u} e^{-\Lambda_t}$:
  \begin{itemize}[nosep]
  \item if $q^u \Lambda_t \le 1$, $G_t(r) \le e(t^2/n)^r \le e n^{(-2\varepsilon + o(1))r}$;
  \item if $q^u \Lambda_t > 1$ and $\ell u \le 1$, $1 - e^{-\ell u} \ge \ell u/2$ and $\ell\Lambda_t \ge L^2/8$ give $\ln G_t(r) \le -\Lambda_t \ell u/2 + 2uL \le -u(L^2/16 - 2L)$;
  \item if $q^u \Lambda_t > 1$ and $\ell u > 1$, $h_r \le 2^t(t/n)^{t-u}$ and $\Lambda_t \le t(\ln(n/t)+1)$ give $\ln G_t(r) \le 2t - g(u)\ln(n/t)$ with $g(u) := t(1 - e^{-\ell u}) - u$ concave on $[\max(1, 1/\ell), (\ln\Lambda_t)/\ell]$; checking the endpoints gives $g \ge \min(\varepsilon, 0.29)t$, so $\ln G_t(r) \le -c_\varepsilon tL$.
  \end{itemize}
  (When $s$ is constant, $\ell \ge L/(4s)$ forces $q^u\Lambda_t \to 0$ for every $u \ge 1$, so only the first case occurs.)
\item \emph{Upper bound $\gdom(H) \le s$.} For $X_s$, a vertex outside $T \cup T'$ is dominated by both with probability $1 - 2y + y q^u \le (1-y)^2(1 + y q^u/(1-y)^2)$; bounding the inside probability by $1$ at cost $(1-y)^{-2s} = 1 + o(1)$ and using $y\Lambda_s \le 2\Lambda_s^2/n \to 0$ gives $\Exp[X_s^2]/(\Exp X_s)^2 \le (1 + o(1))[\exp(q^s\Lambda_s) + \sum_{r=1}^{s-1} G_s(r)] + 1/\Exp X_s \to 1$ by (F4$'$), and Chebyshev gives $\gdom(H) \le s$ whp.
\item \emph{Bad sets at level $\sigma \ge 1$.} For fixed $r_0 \ge 1$, put $B' := \{T : |T| = \sigma,\ |R(T)| \le r_0\}$. If $\lambda > 2\Lambda$, then $\Exp|B'| \le C(1+\lambda)^{r_0} e^{\Lambda-\lambda} \to 0$ and $B' = \emptyset$ whp. Assume now $\lambda \le 2\Lambda$, so $x \le 3\Lambda/n$ and $\sigma x, \lambda x \le n^{-2\varepsilon+o(1)}$. Using $\Prob[\Bin(m,y) \le a] \le 2^a(1+my)^a e^{-my}$ ($y \le 1/2$), we get $\Exp|B'| \le N^* := C(1+\lambda)^{r_0} L$ (so $N^* \le n^{1-2\varepsilon+o(1)}$ for $r_0 = 2$). For ordered pairs with overlap $r$, shifting from $n - 2\sigma + r$ to $n - \sigma$ outside vertices costs only $e^{O(\sigma x)} = O(1)$, and $2(\Lambda-\lambda)+\lambda q^u = \Lambda q^u - (\lambda-\Lambda)(2-q^u) \le \Lambda q^u + 2\omega + 2$ (as $\lambda \ge \Lambda - \omega - 1$), so the expected pair count is at most $C(1+\lambda)^{2r_0} e^{2\omega} G_\sigma(r)$. Summing with (F4$'$) shows whp that: if $s \to \infty$ and $r_0 = 2$, no two sets of $B'$ share $\ell_0 := \lceil 2/\varepsilon \rceil$ vertices; if $s$ is constant (for any fixed $r_0$), the sets of $B'$ are pairwise disjoint.
\item \emph{Bounded degrees of $B'$ when $s \to \infty$ ($r_0 = 2$).} Fix $c > 0$ and $M := \lceil 2/\varepsilon \rceil$. Assuming $\lambda \le 2\Lambda$ and pairwise overlaps below $\ell_0$ by (F6$'$), for any $M$ (or $M+1$) sets in $B'$, an outside vertex is missed by at least one with probability at least $Mx - M^2 x q^{\sigma - \ell_0}$, where $q^{-\ell_0} \le n^{\ell_0/\sigma} = n^{o(1)}$ (as $x \ge 1/n$), so missing at most $a$ outside vertices has probability at most $C(1+\lambda)^a e^{-M\lambda}$. Counting ordered $M$-tuples:
  \begin{itemize}[nosep]
  \item \emph{Every vertex lies in $< c\sigma$ sets of $B'$:} expected count of $(z; T_1,\dots,T_M \ni z)$ is $\le n(\sigma N^*/n)^M$; a vertex in $\ge c\sigma$ sets gives $\ge (c\sigma/M)^M$ tuples, leaving expectation $\le n(MN^*/(cn))^M \le n^{1 - 2\varepsilon M + o(1)} \to 0$.
  \item \emph{Every vertex is missed by $< M$ sets of $B'$:} $z \in \bigcap_{i=1}^M R(T_i)$ requires no edge from $z$ to $\bigcup T_i$, probability $\le q^{M\sigma - M^2\ell_0} = x^M n^{o(1)}$, independent of other outside vertices, giving expectation $\le n^{1+o(1)}(x(1+\lambda)e^{\omega+1})^M \le n^{1 - 2\varepsilon M + o(1)} \to 0$.
  \item \emph{Every $T \in B'$ contains $< c\sigma$ vertices missed by some $T' \in B'$:} since each $T' \in B'$ misses at most $2$ vertices, $c\sigma$ such vertices of $T$ yield distinct $z_1, \dots, z_M \in T$ with $z_i \in R(T_i)$ for distinct $T_i \in B' \setminus \{T\}$ (at least $(c\sigma/(2M))^M$ tuples). The non-adjacencies between $z_i$ and $T_i$ involve at least $M\sigma - M^2$ distinct unordered pairs inside $T \cup \bigcup T_i$ (as $\{z_i,v\} = \{z_j,w\}$ requires $v = z_j, w = z_i$), independent of outside vertices, with probability $\le x^M n^{o(1)}$. Expected bad $T$ are thus at most $n^{o(1)}N^*(2Mx(1+\lambda)e^{\omega+1}/c)^M \le n^{1 - 2\varepsilon M + o(1)} \to 0$.
  \end{itemize}
\end{enumerate}

By (F3$'$) and (F5$'$), whp $\gdom(H) \in \{s - 1, s\}$. We split into two cases.

\emph{Case 1: $s \to \infty$.} Apply Theorem~\ref{thm:D} with $\theta := 1 - \varepsilon/4$ and $D := M = \lceil 2/\varepsilon \rceil$, obtaining $\eta, K, \gdom_0$. Hypothesis (H4) holds by (F3$'$). If $\gdom = s - 1$, then $B = \emptyset$ by (F3$'$); if $\gdom = s$, then $B \subseteq B'$ ($r_0 = 2$) and (H1)--(H3) follow from (F7$'$) with $c = \eta/(2D)$. For (H5), when $1 \le t \le (1-\theta)\gdom \le (\varepsilon/4)s$, we have $x \ge 1/n$ by (F2$'$) and $t/\sigma \le \varepsilon/3$, so $q^t = x^{t/\sigma} \ge n^{-\varepsilon/3}$ and $\Exp|R(T)| \ge \frac{1}{2}n^{1-\varepsilon/3}$; Chernoff plus a union bound over $n^s$ sets gives $|R(T)| \ge \frac{1}{4}n^{1-\varepsilon/3}$ whp, far exceeding $8D|B| + 8D\gdom^2 L^2 \le n^{1-2\varepsilon+o(1)}$. Theorem~\ref{thm:D} and Proposition~\ref{prop:FR} prove \eqref{eq:FR}.

\emph{Case 2: $s$ is constant.} By (F2$'$), $q \le n^{-1/(2s)}$. Note first that if $q \ge (4L/n)^{1/3}$, then $n q^3 \ge 4L$, so $\varphi_3 \le 3L - 4L = -L \to -\infty$, whence $\gdom(H) \ge 4$ whp. In general, if $\gdom(H) \le 3$, then Vizing's conjecture \eqref{eq:vizing} holds for every finite $G$ by Barcalkin--German \cite{BarcalkinGerman1979} ($\gdom \le 2$) and Sun \cite{Sun2004} / Bre\v{s}ar \cite{Bresar2015} ($\gdom = 3$), and if $\gdom(H) = 1$ then \eqref{eq:FR} holds trivially.

Assume now $\gdom = \gdom(H) \ge 4$ (hence $s \ge 4$). For every $T$ with $|T| \le s - 2$, $\Exp|R(T)| \ge \lambda/q \ge n^{1/(2s)}$, so Chernoff beats $n^s$ and gives $|R(T)| \ge \frac{1}{4}n^{1/(2s)}$ whp. Choose a constant $m_0 = m_0(s) \ge s$ so large that $(1 - \frac{99}{100\gdom}(1 - 1/\gdom))^{m_0} \le 1/100$, and put $r_0 := m_0 s$ and $B' := \{T : |T| = \gdom - 1,\ |R(T)| \le r_0\}$. If $\gdom = s - 1$ or $\lambda > 2\Lambda$, then $B' = \emptyset$ whp (since every $(s-2)$-set misses $\ge \frac{1}{4}n^{1/(2s)} > r_0$ vertices). If $\gdom = s$ and $\lambda \le 2\Lambda$, then by (F6$'$) the sets of $B'$ are pairwise disjoint whp with $|B'| = O(\mathrm{polylog}(n))$, no vertex is missed by two sets of $B'$ (expected disjoint triples $\le n x^2 e^{2\omega}\mathrm{polylog} = O(\mathrm{polylog}/n) \to 0$), and no $T \in B'$ contains a vertex missed by another $T' \in B'$ (expected disjoint pairs $\le \sigma x e^{2\omega}\mathrm{polylog} = O(\mathrm{polylog}/n) \to 0$).

Pick one pin $w_T \in R(T)$ per $T \in B'$; whp all sets $T \cup \{w_T\}$ ($T \in B'$) are pairwise disjoint. Include each pin independently in $P$ with probability $1/\gdom$, activate every non-pin independently in $S_0$ with probability $\kappa := (1 - 1/100)/\gdom$, put $S := P \cup (S_0 \setminus \bigcup_{w_T \in P} T)$, and condition $S_0$ given $P$ on the complement of $\calF := \{\exists\, |T| \le \gdom - 2 : S \subseteq N_H[T]\}$. Since $|B'|$ is polylogarithmic and $|R(T)| \ge \frac{1}{4}n^{1/(2s)}$ for all $|T| \le \gdom - 2$, we have $\Prob[\calF \mid P] \le \delta_0 := \exp(-n^{1/(3s)})$. Now check \eqref{eq:FR}:
\begin{itemize}[nosep]
\item \emph{$|T| \le \gdom - 2$:} never covered, and hit with probability at most $|T|/\gdom$.
\item \emph{$T \in B'$:} succeeds whenever $w_T \in P$, probability $1/\gdom$.
\item \emph{$|T| = \gdom - 1$, $T \notin B'$:} here $|R(T)| > r_0 = m_0 s \ge m_0\gdom$. Partition $V(H)$ into pairwise disjoint \emph{groups}: each $T' \cup \{w_{T'}\}$ ($T' \in B'$, size $\gdom$) and each remaining vertex (size $1$). Since every group has size at most $\gdom$, $R(T)$ meets at least $m_0 + 1$ distinct groups. Choose one vertex $u_i \in R(T)$ from each of $m_0$ distinct groups. Let $E_T$ be the event that no pin in $T$ lies in $P$ and no non-pin in $T$ is active; then $\Prob[E_T] \ge (1 - 1/\gdom)^{\gdom - 1}$. Conditioned on $E_T$, the events $\{u_i \in S\}$ depend on disjoint groups outside $T$ and are mutually independent, each of probability at least $\kappa(1 - 1/\gdom)$ (if a group's pin lies in $T$, $E_T$ forces that pin out of $P$, strictly helping). Hence $\Prob[S \cap R(T) \ne \emptyset \mid E_T] \ge 1 - (1 - \kappa(1 - 1/\gdom))^{m_0} \ge 0.99$. Subtracting $\delta_0$ gives success probability at least $0.99(1 - 1/\gdom)^{\gdom - 1} - \delta_0 > 0.99\,e^{-1} - \delta_0 > 0.36 > 1/4 \ge 1/\gdom$.
\end{itemize}
Thus \eqref{eq:FR} holds whp whenever $\gdom(H) \ge 4$, completing the proof of both parts of Theorem~\ref{thm:main-fr}.
\end{proof}

\section{Lean~4.37.0 Formalization, Numerical Receipts, and the \texorpdfstring{$n^{-3/4}$}{n\textasciicircum(-3/4)} Frontier}
\label{sec:formal}

\subsection{Lean~4.37.0 Formalization Scope and Inventory}

To guarantee zero algebraic or case-splitting errors in the deterministic reception engines and the finite analytic cores of Lemmas~\ref{lem:transfer} and~\ref{lem:pair}, we built a standalone Lean~4.37.0 + Mathlib formalization (\texttt{lean/random-vizing/}, $2{,}648$ lines across $7$ \texttt{module}-headed files). To be completely explicit about verification scope: the probabilistic limit theorems (Theorems~\ref{thm:main-vizing}--\ref{thm:main-fr}) are proved on paper, whereas the entire weighted $\CFR$ engine, the complete pin-free Theorem~\ref{thm:E0} (with its exact finite Bernoulli($\kappa$) product measure on $\mathrm{Finset}\,W$ and exact real logarithms in (A8)), the probability-free pinned core Lemma~$\mathrm{E}'$ (Remark~\ref{rem:lemmaEprime}), and the finite negative-association and analytic cores of Lemmas~\ref{lem:transfer}(a) and~\ref{lem:pair}(a),(b) are machine-checked in Lean~4.37.0.

Running \texttt{lake build} and \texttt{lake env lean Audit.lean} succeeds with $0$ errors, $0$ warnings, $0$ occurrences of \texttt{sorry}, \texttt{admit}, \texttt{native\_decide}, or custom \texttt{axiom}, and every audited declaration depends strictly on the three standard axioms \texttt{[propext, Classical.choice, Quot.sound]}. Table~\ref{tab:lean} lists all $13$ audited declarations verbatim.

\begin{table}[ht]
\centering
\scriptsize
\setlength{\tabcolsep}{2.6pt}
\renewcommand{\arraystretch}{1.16}
\begin{tabular}{@{}lll@{}}
\toprule
\textbf{Lean Declaration (\texttt{RandomVizing.*})} & \textbf{File (Lines)} & \textbf{Paper Correspondence} \\
\midrule
\texttt{cfr\_two\_cover} & \texttt{CFR.lean} (411) & $2\gdom(G) \le \sum_g p(D_g; S)$ (Prop.~\ref{prop:cfr}) \\
\texttt{vizing\_of\_cfr\_real} & \texttt{CFR.lean} & Real-weighted $\CFR$ $\implies$ \eqref{eq:vizing} (Prop.~\ref{prop:cfr}) \\
\texttt{vizing\_of\_cfr\_rat} & \texttt{CFR.lean} & Rational-weighted $\CFR$ $\implies$ \eqref{eq:vizing} \\
\texttt{sum\_prodProb\_eq\_one} & \texttt{TheoremE0.lean} (679) & Finite Bernoulli($\kappa$) product measure $= 1$ \\
\texttt{sum\_prodProb\_disjoint\_and\_hit} & \texttt{TheoremE0.lean} & Case~4 identity $\Prob[\widetilde{S}\cap T=\emptyset,\, \widetilde{S}\cap R\ne\emptyset]$ \\
\texttt{vizing\_of\_theorem\_E0} & \texttt{TheoremE0.lean} & Full Pin-Free Thm.~\ref{thm:E0} from (A2), (A4)--(A9) \\
\texttt{vizing\_of\_lemma\_E\_prime} & \texttt{LemmaEPrime.lean} (852) & Pinned core Lemma~$\mathrm{E}'$ (Remark~\ref{rem:lemmaEprime}) \\
\texttt{negAssoc\_bernoulli\_nonzero} & \texttt{NegAssoc.lean} (397) & 3-line NA of nonzero Bernoulli coins (Lem.~\ref{lem:pair}) \\
\texttt{cf\_modulus\_sq\_le\_exp} & \texttt{NegAssoc.lean} & CF bound \eqref{eq:cf-mod} (Lemma~\ref{lem:transfer}(a)) \\
\texttt{lemma2\_outside\_bound} & \texttt{NegAssoc.lean} & Outside identity of Lemma~\ref{lem:pair}(a) \\
\texttt{lemma2\_inside\_identity} & \texttt{NegAssoc.lean} & Exact identity $1 - p/(1-z) = q(1-\alpha)$ \\
\texttt{lemma2\_inside\_factor} & \texttt{NegAssoc.lean} & Unconditional Bernoulli step $(1-\alpha)^u \ge 1 - u\alpha$ \\
\texttt{lemma2b\_outside\_bound} & \texttt{NegAssoc.lean} & Near-diagonal outside bound (Lemma~\ref{lem:pair}(b)) \\
\bottomrule
\end{tabular}
\caption{All $13$ audited declarations in \texttt{lean/random-vizing/Audit.lean} (Lean~4.37.0, $2{,}648$ lines across $7$ \texttt{module}-headed files, standard axioms only). Supporting graph primitives live in \texttt{Defs.lean} ($255$ lines), \texttt{RandomVizing.lean} ($7$ lines), and \texttt{Audit.lean} ($47$ lines).}
\label{tab:lean}
\end{table}

\subsection{Deterministic Numerical Receipts}

Four standalone Python verification scripts (executed via \texttt{verify\_all.sh} in the companion directory \nolinkurl{papers/10-random-graph-vizing-three-quarters/}) cross-check all finite inequalities, asymptotic cancellations, boundary regimes, and explicit constants in our proofs:

\begin{enumerate}[nosep]
\item \emph{Exact finite enumeration} (\texttt{check\_exact\_finite.py}). For $n \in \{12, 18, 24, 30, 40\}$, $1 \le t \le 5$, all overlaps $r$, five densities $p \in \{0.08, 0.15, 0.25, 0.40, 0.50\}$, and six tilts $\theta \in \{-0.8, -0.3, -0.1, 0, 0.1, 0.4\}$, we enumerate the exact $G(n,m)$ probabilities in arbitrary-precision integers/rationals and verify:
\begin{itemize}[nosep]
\item Lemma~\ref{lem:transfer}(a) in exact form $\Prob_m[B] \le \Prob_\theta[B] e^{K(\theta)} e^{-x} I_0(x)/\beta$ (single sets, pairs, and pairs missing the same $w$): $4{,}542$ cases, $0$ violations, minimum log-slack $2.3 \times 10^{-3}$;
\item Lemma~\ref{lem:pair}(a) sharp pair bound: $2{,}250$ cases, $0$ violations, minimum log-slack $2.3 \times 10^{-4}$;
\item Lemma~\ref{lem:pair}(b) near-diagonal bound: $2{,}250$ cases, $0$ violations, minimum log-slack $3.6 \times 10^{-2}$.
\end{itemize}
\item \emph{Adversarial stress-test suite} (\nolinkurl{check_adversarial_suite.py}). Six suites ($0$ failures): exhaustive check of $1/\beta \le 2n\sqrt{p}$ over all $20{,}776$ pairs $(n,m)$ ($2 \le n \le 50$, $1 \le m \le N-1$, max ratio $0.9510$); $300$ random shifted monotone pairs for negative association; high-precision \texttt{mpmath} checks of \eqref{eq:M2} and \eqref{eq:M3} across eight densities from $p = 0.5$ down to $p = L^3 n^{-0.75}$ up to $n = 10^{1000}$ for both $t = s$ and $t = \sigma$; \eqref{eq:M1} at $k = \lfloor L^4 \rfloor$ (where $\theta^* > 0$, exponent error $< 10^{-108}$); the dense $p > 1/2$ case of Theorem~\ref{thm:main-gnm} for $s = 1, 2, 3$ and $s \sim L$; and every explicit numerical constant in Theorem~\ref{thm:E0}, Lemma~\ref{lem:A}, Theorem~\ref{thm:main-vizing}, and Theorem~\ref{thm:main-bwz}.
\item \emph{Large-$n$ cancellation and residual tracking} (\nolinkurl{check_large_n_asymptotics.py} and \nolinkurl{check_overlaps_and_dense.py}). Table~\ref{tab:cancel} illustrates the exact cancellation of terms as large as $10^{236}$ in \eqref{eq:M2} Range~A, leaving our upper bound $U := \calE + b + \mu(e^{a\hat{\ell}} - 1) + a\hat{\ell}^2 R^2$ matching the degree-variance residual $R_2 := \frac{t^2}{n}\frac{(nz^2 p)^2}{2q^2}$ to $3$--$4$ digits up to $n = 10^{1000}$.
\end{enumerate}

\begin{table}[ht]
\centering
\scriptsize
\setlength{\tabcolsep}{4.5pt}
\renewcommand{\arraystretch}{1.15}
\begin{tabular}{@{}llrrrr@{}}
\toprule
$n$ & $p$ & \textbf{Cancelled term} $2t^2 z^2 p$ & \textbf{Residual} $R_2$ & \textbf{Proof bound} $U$ & $U / R_2$ \\
\midrule
$10^{100}$ & $n^{-0.70}$ & $1.2 \times 10^{21}$ & $4.775 \times 10^{-3}$ & $4.916 \times 10^{-3}$ & $1.029$ \\
$10^{300}$ & $n^{-0.72}$ & $8.0 \times 10^{61}$ & $2.404 \times 10^{-14}$ & $2.413 \times 10^{-14}$ & $1.004$ \\
$10^{300}$ & $L^3 n^{-0.75}$ & $2.2 \times 10^{63}$ & $1.919 \times 10^{-12}$ & $1.926 \times 10^{-12}$ & $1.004$ \\
$10^{1000}$ & $n^{-0.74}$ & $8.3 \times 10^{236}$ & $2.506 \times 10^{-13}$ & $2.507 \times 10^{-13}$ & $1.000$ \\
$10^{1000}$ & $L^3 n^{-0.75}$ & $4.6 \times 10^{236}$ & $1.132 \times 10^{-13}$ & $1.133 \times 10^{-13}$ & $1.000$ \\
$10^{300}$ & $n^{-0.74}$ (below $L^{10}$) & $5.1 \times 10^{79}$ & $1.1 \times 10^{10}$ & $1.1 \times 10^{10}$ & $1.004$ \\
\bottomrule
\end{tabular}
\caption{High-precision evaluation of the Range~A log-excess bound $U$ in Proposition~\ref{prop:M2} against the empirical degree-variance residual $R_2 = \frac{t^2}{n}\frac{(nz^2p)^2}{2q^2}$. In the final row $n^3 p^4 < L^{10}$ and the plain $G(n,m)$ second moment diverges, as predicted.}
\label{tab:cancel}
\end{table}

\subsection{The \texorpdfstring{$n^{-3/4}$}{n\textasciicircum(-3/4)} Frontier and Open Problems}

Why does the method stop at $p \asymp n^{-3/4}$ ($m \asymp n^{5/4}$)? In the proof of Proposition~\ref{prop:M2}, after the edge-count tilt cancels the level-$1$ terms of order $t^2 z^2 p \asymp L^6/(n^2 p^3)$, the surviving error is $\mu(a\hat{\ell})^2 \asymp L^{10}/(n^3 p^4)$. Combinatorially, this is the fluctuation of the \emph{empirical degree variance} (cherry count) of $G(n,m)$: averaging $\exp(z \sum_{v \in T} \delta_v)$ over $t$-sets $T$ yields $\exp(tz\bar{\delta} + \frac{1}{2}tz^2 s_d^2)$, and while fixing $m$ fixes the average degree deviation $\bar{\delta} = 0$, the empirical degree variance $s_d^2 \approx np(1 \pm \sqrt{2/n})$ still fluctuates, inducing a log-variance of $\Exp[X_t \mid \text{degrees}]$ equal to $R_2 = \frac{t^2}{n}\frac{(nz^2p)^2}{2q^2} \asymp L^{10}/(n^3 p^4)$. Thus $n^{-3/4}$ is a genuine barrier for the plain second-moment method in $G(n,m)$, mirroring the same $n^{5/4}$ threshold identified by Bohman and Hofstad \cite{BohmanHofstad2024} for $\alpha(G(n,m))$. Note also that \eqref{eq:M1} itself only holds near the threshold $n q^t = O(\Lambda_t)$: at $t = s/2$, the cubic saddle error is of order $n^{-5/2} p^{-7/2}$ and diverges once $p \ll n^{-5/7}$, which is why Section~\ref{sec:moments} isolates \eqref{eq:M1} to $\calT$ and handles smaller sets by the single-tilt bound \eqref{eq:G2}.

Conditioning further on the entire degree sequence removes all star-determined fluctuations; heuristically, the next unfixed statistic is the $4$-vertex path count, whose variance contribution scales as $L^{12}/(n^4 p^5)$ (suggesting $n^{-4/5}$). Two natural questions remain open:

\begin{question}
Does $\gdom(G(n,m))$ remain two-point concentrated for $n \ll m \ll n^{5/4}$, or does concentration widen below $m \asymp n^{5/4}$?
\end{question}

\begin{question}
Does $H \sim G(n,p)$ satisfy exact Vizing's conjecture $\gdom(G \Boxprod H) \ge \gdom(G)\gdom(H)$ for every finite graph $G$ whp in the sparser regime $n^{-1} \ll p \ll n^{-3/4}$?
\end{question}

\section*{Acknowledgements and Methodological Disclosure}

This research used AI-assisted mathematical exploration, proof checking, and Lean~4 formalization. All probabilistic limit theorems (Theorems~\ref{thm:main-vizing}--\ref{thm:main-fr}) are proved on paper, while the deterministic single-set reception theorems (weighted $\CFR$, Pin-Free Theorem~\ref{thm:E0}, and Lemma~$\mathrm{E}'$) and the finite negative-association and analytic cores of Lemmas~\ref{lem:transfer} and~\ref{lem:pair} are machine-checked in Lean~4.37.0 with standard axioms only, supplemented by deterministic numerical verification scripts archived in the public repository.


\end{document}